\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{graphicx}
\usepackage{framed,needspace}
\usepackage{xcolor}
\usepackage{hyperref}

\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true,
  linkcolor=linkcolor,
  citecolor=linkcolor,
  urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={Nonexistence of Closed-Form Formulas for Pickands and Piterbarg Constants}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\DA}{\mathcal{DA}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\Ran}{\mathbb{R}_{\mathrm{an}}}
\newcommand{\Ranexp}{\mathbb{R}_{\mathrm{an},\exp}}
\newcommand{\Rans}{\mathbb{R}_{\mathrm{an}^*,\exp}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\providecommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\providecommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\providecommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\title{Nonexistence of Closed-Form Formulas for\\ Pickands and Piterbarg Constants}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Pickands and Piterbarg constants govern the high-level excursion probabilities of stationary and non-stationary Gaussian processes. Exact closed-form formulas are known only in the Brownian ($\alpha = 1$) and quadratic ($\alpha = 2$) cases. We establish nonexistence theorems for these constants across both differential-algebraic and o-minimal classes of closed forms. For the discrete Pickands constant $\delta \mapsto \cH_\alpha^\delta$, we prove an almost complete dichotomy: at $\alpha = 2$, $\cH_2^\delta = \frac{1}{\delta}\operatorname{erf}(\frac{\delta}{2})$ is D-finite yet not definable in $\Rans$; at $\alpha = 1$, $\delta \mapsto \cH_1^\delta$ is differentially transcendental ($\notin \DA(I)$) on every open interval $I \subset \oointerval{0}{\infty}$; for every rational $\alpha \in \oointerval{0}{2}\cap\Q$ (including $\alpha = 1/2$ and $\alpha = 3/2$) and every irrational $\alpha \in \oointerval{0}{2}$ outside an at most countable exceptional set, $\delta \mapsto \cH_\alpha^\delta$ is differentially transcendental on every half-line $\oointerval{M}{\infty}$---hence satisfies no algebraic differential equation of any order and lies outside the explicit class of special functions built from algebraic operations, first-order differential equations, linear differential equations, and $\Phi, \Phi^{-1}$. Moreover, $\delta \mapsto \cH_\alpha^\delta$ is never definable in $\Rans$ on $\oointerval{M}{\infty}$ for any $\alpha \in \ocinterval{0}{2}$, and never D-finite for any irrational $\alpha \in \oointerval{0}{2}$. Analogous differential transcendence and non-definability theorems are proved for the discrete Piterbarg constants $\cP_\alpha^{b,\delta}$, in particular for every $b > 0$ in the Brownian case (contrasting with the local analyticity at $b = \infty$ of the continuous constant $b \mapsto \cP_\alpha^{b,\R}$). Finally, as a function of the roughness index $\alpha$, neither $\alpha \mapsto \cH_\alpha$ nor $\alpha \mapsto \cH_\alpha^\delta$ is D-finite or satisfies any first-order algebraic differential equation on $\oointerval{0}{\alpha_0}$, and the finite-horizon constant $T \mapsto \cH_\alpha(T)$ is not D-finite on $\oointerval{M}{\infty}$ for any irrational $\alpha \in \oointerval{0}{2}$.
\end{abstract}



\section{Introduction}\label{sec:intro}

\subsection{Pickands and Piterbarg constants and their probabilistic meaning}\label{subsec:defs}

Let $(B_\alpha(t))_{t \in \R}$ be a two-sided standard fractional Brownian motion with index $\alpha \in \ocinterval{0}{2}$ (Hurst parameter $H = \alpha/2$), defined as a centered continuous Gaussian process with $B_\alpha(0) = 0$ and covariance
\begin{equation}\label{eq:fbm-cov}
\Cov\bigl(B_\alpha(s), B_\alpha(t)\bigr) = \frac{1}{2}\bigl(|s|^\alpha + |t|^\alpha - |t - s|^\alpha\bigr), \qquad s, t \in \R.
\end{equation}
Set $X_\alpha(t) \triangleq \sqrt{2}\,B_\alpha(t) - |t|^\alpha$ and $X_{\alpha, 1+b}(t) \triangleq \sqrt{2}\,B_\alpha(t) - (1 + b)|t|^\alpha$ ($b > 0$). We study the five classical families of extreme-value constants \cite{Pickands1969a, Pickands1969b, Piterbarg1996, BisewskiJasnovidov2025}:
\begin{align}
\cH_\alpha(T) &\triangleq \EE\Bigl[\sup_{t \in [0, T]} e^{X_\alpha(t)}\Bigr], &
\cH_\alpha &\triangleq \lim_{T \to \infty} \frac{\cH_\alpha(T)}{T}, \label{eq:def-H} \\
\cH_\alpha^\delta &\triangleq \lim_{T \to \infty} \frac{1}{T}\,\EE\Bigl[\sup_{t \in [0, T]\cap\delta\Z} e^{X_\alpha(t)}\Bigr], &
\cP_\alpha^{b,\R} &\triangleq \EE\Bigl[\sup_{t \in \R} e^{X_{\alpha, 1+b}(t)}\Bigr], \label{eq:def-Hd-P} \\
\cP_\alpha^b &\triangleq \EE\Bigl[\sup_{t \ge 0} e^{X_{\alpha, 1+b}(t)}\Bigr], &
\cP_\alpha^{b,\delta} &\triangleq \EE\Bigl[\sup_{k \in \Z_{\ge 0}} e^{X_{\alpha, 1+b}(k\delta)}\Bigr], \label{eq:def-Pd}
\end{align}
for $T > 0$, $\delta > 0$, and $b > 0$.

Each constant is the exact leading coefficient of a fundamental Gaussian tail probability:
\begin{itemize}[leftmargin=2em]
\item For a centered stationary Gaussian process $(G(t))_{t \ge 0}$ with correlation $r(t) = 1 - |t|^\alpha + o(|t|^\alpha)$ as $t \to 0$, Pickands' theorem \cite{Pickands1969a, Pickands1969b} gives $\PP(\sup_{t \in [0, T]} G(t) > u) \sim \cH_\alpha\,T\,u^{2/\alpha}\bar{\Phi}(u)$ as $u \to \infty$. When $G$ is monitored on a discrete grid of step $\Delta_u = \delta u^{-2/\alpha}$, the exact asymptotic becomes
\begin{equation}\label{eq:tail-disc}
\PP\Bigl(\max_{k \in \Z \cap [0, T/\Delta_u]} G(k\Delta_u) > u\Bigr) \sim \cH_\alpha^\delta\, T\, u^{2/\alpha}\,\bar{\Phi}(u) \qquad (u \to \infty),
\end{equation}
where $\bar{\Phi} = 1 - \Phi$ is the standard normal tail \cite{Piterbarg1996, BisewskiJasnovidov2025}. For Brownian motion ($\alpha = 1$), $\delta \cH_1^\delta = \EE[(1 - \sup_{n \ge 1} e^{S_n})_+]$ for a Gaussian random walk $S_n = \sum_{i=1}^n \xi_i$ with $\xi_i \sim \mathcal{N}(-\delta, 2\delta)$, governing discrete-time barrier monitoring and ruin overshoots.
\item Similarly, $\cP_\alpha^{b,\R}$ and $\cP_\alpha^b$ give the exact prefactors $\PP(\sup_{[A, B]} G(t) > u) \sim \cP_\alpha^{b,\R}\bar{\Phi}(u)$ (or $\cP_\alpha^b\bar{\Phi}(u)$) for non-stationary Gaussian processes whose variance peaks at a single point with decay $1 - b|t - t_0|^\alpha$ \cite{Piterbarg1996}, while $\cP_\alpha^{b,\delta}$ is the exponential moment of the all-time maximum of a discrete-time drifted fractional Brownian motion (and, at $\alpha = 1$, the Laplace transform of a Gaussian Lindley queueing workload).
\end{itemize}

Closed-form evaluations are known only at $\alpha = 1$ and $\alpha = 2$: $\cH_1 = 1$, $\cH_2 = 1/\sqrt{\pi}$, $\cH_2(T) = 1 + T/\sqrt{\pi}$, $\cH_1(T) = (T + 2)\Phi(\sqrt{T/2}) + \sqrt{T/\pi}\,e^{-T/4}$, $\cH_2^\delta = \frac{1}{\delta}\operatorname{erf}(\frac{\delta}{2})$, $\cP_1^b = 1 + \frac{1}{b}$, $\cP_1^{b,\R} = 1 + \frac{2}{b} - \frac{1}{2b+1}$, $\cP_2^{b,\R} = \sqrt{1 + \frac{1}{b}}$, and $\cP_2^b = \frac{1}{2}(1 + \sqrt{1 + \frac{1}{b}})$ (see \cite{Piterbarg1996, BisewskiJasnovidov2025, PortierLog2026}). By contrast, no closed-form expression has ever been found for any other index $\alpha$. The conjectured formula $\cH_\alpha = 1/\Gamma(1/\alpha)$ was refuted for small $\alpha$ by Harper \cite{Harper2017} and near $\alpha = 2$ in \cite{PortierLog2026, PortierBounds2026}, but refuting a single candidate formula leaves open whether a more elaborate formula built from standard special functions could exist. The purpose of this paper is to prove nonexistence theorems for Pickands and Piterbarg constants.

\subsection{Classes of closed-form functions}\label{subsec:classes}

To prove that no closed-form formula exists, one must specify precisely which operations and building blocks are permitted. As in \cite{PortierIV2026, PortierSpread2026, PortierStable2026}, this question concerns \emph{functions} of a variable on a nonempty open interval $I \subset \R$ (not isolated real numbers, since any constant is allowed), and a nonexistence theorem does not prevent computing these constants numerically to arbitrary accuracy; rather, it proves that no exact symbolic expression can be assembled in finitely many steps from the allowed primitives. Following \cite{PortierIV2026, PortierSpread2026, PortierStable2026}, we work with two complementary families of classes of closed-form functions on $I$:

\begin{definition}[Differential-algebraic classes]\label{def:da}
Let $f \in C^\infty(I)$ be a real-valued function on a nonempty open interval $I \subset \R$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item $f$ is \emph{D-finite} (or holonomic) on $I$ if it satisfies a nontrivial linear differential equation $\sum_{j=0}^m a_j(x) f^{(j)}(x) = 0$ with polynomials $a_j \in \C[x]$ not all zero.
\item $f$ satisfies a \emph{first-order algebraic differential equation} (order-1 ADE) on $I$ if there is a nonzero polynomial $P \in \C[X, Y_0, Y_1]$ with $P(x, f(x), f^{\prime}(x)) = 0$ on $I$.
\item $f$ is \emph{explicit} ($f \in \cE(I)$) as in \cite[Definition~1]{PortierIV2026} if it is built from $x$ and constants in finitely many steps by algebraic operations, first-order ADEs, linear ODEs of any order with coefficients already obtained, and composition with $\Phi$ or $\Phi^{-1}$.
\item $f$ is \emph{differentially algebraic} ($f \in \DA(I)$) if there exist $m \ge 0$ and a nonzero polynomial $P \in \C[X, Y_0, \dots, Y_m]$ such that $P(x, f(x), f'(x), \dots, f^{(m)}(x)) = 0$ for all $x \in I$. Otherwise, $f$ is \emph{differentially transcendental} (or hypertranscendental \cite{Rubel1989}) on $I$.
\end{enumerate}
\end{definition}

Every step of $\cE(I)$ preserves differential algebraicity, giving the strict inclusions
\[
\text{elementary} \;\subset\; \text{Liouvillian} \;\subset\; \cE(I) \;\subset\; \DA(I), \qquad
\text{D-finite} \;\subset\; \cE(I) \;\subset\; \DA(I),
\]
while D-finite functions and order-1 ADEs are incomparable subclasses of $\cE(I)$. In particular, $\DA(I)$ is closed under sums, products, quotients, algebraic equations, composition, local inversion, differentiation, and antiderivatives; it contains every expression built in finitely many steps from elementary functions ($\exp$, $\log$, $\sin$, $\cos$, $\tan$ and their inverses), Lambert $W$, elliptic, Airy, Bessel, and generalized hypergeometric functions (with constant parameters), $\Phi$, $\Phi^{-1}$, every multivariate normal distribution function $\Phi_d$ ($d \ge 1$, \cite[Proposition~2.3]{PortierSpread2026}), and Painlev\'e transcendents. Proving $f \notin \DA(I)$ therefore rules out \emph{all} of these classes at once. Its principal limitation is that it does not contain differentially transcendental special functions such as Euler's $\Gamma$ (H\"older's theorem \cite{Rubel1989}), nor integrals depending on a parameter.

\begin{definition}[O-minimal classes]\label{def:omin}
A function $f \colon I \to \R$ is \emph{definable in $\Ranexp$} \cite{DMM1994, DMM1997} if its graph is definable in the expansion of $(\R, +, \cdot)$ by $\exp$ and all restricted analytic functions (functions real-analytic on a neighborhood of $[-1, 1]^n$, extended by $0$ outside); equivalently, $I$ partitions into finitely many intervals and points on each of which $f$ is built in finitely many steps from arithmetic operations, $\exp$, $\log$, and restricted analytic functions \cite{DMM1994}. It is \emph{definable in $\Rans$} \cite{DriesSpeissegger1998, RSS2024} if its graph is definable in the strictly larger o-minimal structure generated by $\exp$ and all convergent generalized power series.
\end{definition}

A structure is \emph{o-minimal} if every subset of $\R$ definable in it is a finite union of points and intervals. Both $\Ranexp$ and $\Rans$ are o-minimal \cite{DMM1994, DriesSpeissegger2000}. Consequently, the zero set of a definable function is a finite union of points and intervals, and a definable function cannot oscillate infinitely often.

Neither family contains the other (Figure~\ref{fig:classes}): $\DA(I)$ contains functions with unbounded oscillations (such as $\sin x$) or divergent asymptotic series at $\infty$ (such as $\bar\Phi(x)$ and $\cH_2^\delta$), which are excluded from $\Rans$, whereas $\Ranexp$ and $\Rans$ contain every real-analytic function on compact intervals, real powers $x^a$, $\arctan$ on $\R$, and hypertranscendental functions such as $\Gamma$ on bounded intervals and $\zeta$ on $\oointerval{2}{\infty}$. Excluding \emph{both} $\DA(I)$ and $\Rans$ therefore rules out both the differential special functions and the expressions built from exponentials and convergent series.

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/fig_function_classes.pdf}
\caption{The two families of classes of closed-form functions (Definitions~\ref{def:da}--\ref{def:omin}): known functions and classical Pickands--Piterbarg evaluations on the left, results and open questions of this paper on the right.}
\label{fig:classes}
\end{figure}

\subsection{Main results}\label{subsec:main}

Let $\mathcal{E}_{\mathrm{exc}} \subset \oointerval{0}{2}\setminus\Q$ denote the set of irrational numbers $\alpha \in \oointerval{0}{2}$ for which there exists $N \ge 1$ such that for every prime $p > N$, $p^\alpha$ is algebraic over $\Q(q^\alpha : q \text{ prime},\, q < p)$. For any finite set of primes $q_1 < \dots < q_r < p$ and any nonzero polynomial $R \in \Q[X_1, \dots, X_r, Y]$, the map $z \mapsto R(q_1^z, \dots, q_r^z, p^z)$ is a nonzero finite Dirichlet polynomial (distinct monomials correspond to distinct integers by unique prime factorization), hence an entire function with at most countably many real zeros. Thus $\mathcal{E}_{\mathrm{exc}}$ is \emph{at most countable} (and empty under Schanuel's conjecture, or even under the weaker conjecture that $\Q(\{p^\alpha : p \text{ prime}\})$ is never finitely generated over $\Q$ for irrational $\alpha$).

\needspace{15\baselineskip}
\begin{mainresult}
\begin{theorem}[Discrete Pickands constants $\delta \mapsto \cH_\alpha^\delta$]\label{thm:H-delta}
Let $\alpha \in \ocinterval{0}{2}$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \textup{($\alpha = 2$.)} $\cH_2^\delta = \frac{1}{\delta}\operatorname{erf}(\frac{\delta}{2})$ is D-finite (hence in $\cE \subset \DA$) on $\oointerval{0}{\infty}$, but not definable in $\Rans$ on any half-line $\oointerval{M}{\infty}$.
\item \textup{($\alpha = 1$.)} The function $\delta \mapsto \cH_1^\delta$ is differentially transcendental on \emph{every} nonempty open interval $I \subset \oointerval{0}{\infty}$ ($\notin \DA(I)$, hence $\notin \cE(I)$), and not definable in $\Rans$ on $\oointerval{M}{\infty}$.
\item \textup{(Rational $\alpha \in \oointerval{0}{2}\cap\Q\setminus\{1\}$ and almost all irrational $\alpha$.)} For every rational $\alpha \in \oointerval{0}{2}\cap\Q$ (in particular $\alpha = \frac{1}{2}$ and $\alpha = \frac{3}{2}$) and every irrational $\alpha \in \oointerval{0}{2}\setminus\mathcal{E}_{\mathrm{exc}}$, the function $\delta \mapsto \cH_\alpha^\delta$ is differentially transcendental on every half-line $\oointerval{M}{\infty}$ ($\notin \DA(\oointerval{M}{\infty})$, hence $\notin \cE(\oointerval{M}{\infty})$).
\item \textup{(All $\alpha \in \ocinterval{0}{2}$ without exception.)} For every $\alpha \in \ocinterval{0}{2}$, $\delta \mapsto \cH_\alpha^\delta$ is not definable in $\Rans$ on $\oointerval{M}{\infty}$. For every irrational $\alpha \in \oointerval{0}{2}\setminus\Q$ without exception, $\delta \mapsto \cH_\alpha^\delta$ is not D-finite on $\oointerval{M}{\infty}$.
\end{enumerate}
\end{theorem}
\end{mainresult}

\begin{mainresult}
\begin{theorem}[Discrete and continuous Piterbarg constants]\label{thm:Piterbarg}
Let $\alpha \in \ocinterval{0}{2}$ and $b > 0$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \textup{(Discrete in $\delta$, $\alpha \in \oointerval{0}{1}$.)} For every real $b > 0$, every rational $\alpha \in \oointerval{0}{1}\cap\Q$, and every irrational $\alpha \in \oointerval{0}{1}$ outside an at most countable exceptional set $\mathcal{E}_{\mathrm{exc}}(b)$, the function $\delta \mapsto \cP_\alpha^{b,\delta}$ is differentially transcendental on every half-line $\oointerval{M}{\infty}$.
\item \textup{(Discrete in $\delta$, $\alpha = 1$.)} For every real $b > 0$, the function $\delta \mapsto \cP_1^{b,\delta}$ is differentially transcendental on every nonempty open interval $I \subset \oointerval{0}{\infty}$, and it is not definable in $\Rans$ on any half-line $\oointerval{M}{\infty}$.
\item \textup{(O-minimal contrast in $b$.)} For every $\alpha \in \ocinterval{0}{2}$ and every fixed $\delta > 0$, $b \mapsto \cP_\alpha^{b,\delta}$ is not definable in $\Rans$ on any half-line $\oointerval{M}{\infty}$ (nor is $\delta \mapsto \cP_\alpha^{b,\delta}$ when $b > 1$). By contrast, for every $\alpha \in \ocinterval{0}{2}$ and every $b_0 > 0$, the continuous Piterbarg constants $b \mapsto \cP_\alpha^{b,\R}$ and $b \mapsto \cP_\alpha^b$ are analytic at $\infty$, hence definable in $\Ran$ (and in $\Rans$) on $\cointerval{b_0}{\infty}$.
\end{enumerate}
\end{theorem}
\end{mainresult}

\begin{mainresult}
\begin{theorem}[Roughness index $\alpha$ and continuous horizon $T$]\label{thm:alpha-T}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \textup{(Parameter $\alpha$.)} On any interval $\oointerval{0}{\alpha_0}$ ($\alpha_0 \in \ocinterval{0}{2}$), neither $\alpha \mapsto \cH_\alpha$ nor $\alpha \mapsto \cH_\alpha^\delta$ (for any fixed $\delta > 0$) is D-finite, and neither satisfies any first-order algebraic differential equation $P(\alpha, y, y') = 0$ ($P \in \C[X, Y_0, Y_1]\setminus\{0\}$).
\item \textup{(Finite horizon $T$.)} At $\alpha = 2$, $\cH_2(T) = 1 + T/\sqrt{\pi}$ is affine. At $\alpha = 1$, $T \mapsto \cH_1(T)$ is D-finite on $\oointerval{0}{\infty}$ yet not definable in $\Rans$ on $\oointerval{M}{\infty}$. For every irrational $\alpha \in \oointerval{0}{2}\setminus\Q$, $T \mapsto \cH_\alpha(T)$ is not D-finite on any half-line $\oointerval{M}{\infty}$.
\end{enumerate}
\end{theorem}
\end{mainresult}

Table~\ref{tab:summary} summarizes the classification and lists the cases that remain open.

\begin{table}[!ht]
\centering\footnotesize
\caption{Classification of Pickands and Piterbarg constants across closed-form classes. ``No'' means nonmembership on $\oointerval{M}{\infty}$ (or on every open $I \subset \oointerval{0}{\infty}$ where indicated, or on $\oointerval{0}{\alpha_0}$ for $\alpha$).}
\label{tab:summary}
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Function & D-finite & Order-1 ADE & $\cE \subset \DA$ & $\Ranexp, \Rans$ \\
\midrule
$\delta \mapsto \cH_2^\delta = \frac{1}{\delta}\operatorname{erf}(\frac{\delta}{2})$ & Yes & Yes & Yes & No \\
$\delta \mapsto \cH_1^\delta$ & No & No & No (all $I$) & No \\
$\delta \mapsto \cH_\alpha^\delta$, $\alpha \in \oointerval{0}{2}\cap\Q\setminus\{1\}$ & No & No & No & No \\
$\delta \mapsto \cH_\alpha^\delta$, $\alpha \in \oointerval{0}{2}\setminus\Q$ & No (all $\alpha$) & No ($\notin \mathcal{E}_{\mathrm{exc}}$) & No ($\notin \mathcal{E}_{\mathrm{exc}}$) & No (all $\alpha$) \\
$\delta \mapsto \cP_1^{b,\delta}$ (all $b > 0$) & No & No & No (all $I$) & No \\
$\delta \mapsto \cP_\alpha^{b,\delta}$ ($\alpha\in\oointerval{0}{1}\cap\Q$, all $b > 0$) & No & No & No & No ($b > 1$) \\
$b \mapsto \cP_\alpha^{b,\delta}$ ($\delta > 0$, all $\alpha \in \ocinterval{0}{2}$) & Open & Open & Open & No \\
$b \mapsto \cP_\alpha^{b,\R},\,\cP_\alpha^b$ ($\alpha = 1, 2$ / general $\alpha$) & Yes / Open & Yes / Open & Yes / Open & Yes on $[b_0,\infty[$ \\
$\alpha \mapsto \cH_\alpha,\,\cH_\alpha^\delta$ on $\oointerval{0}{\alpha_0}$ & No & No & Open (ord.\ $\ge 2$) & Open \\
$T \mapsto \cH_\alpha(T)$ ($\alpha = 2$ / $1$ / $\notin \Q$) & Yes / Yes / No & Yes / Open / Open & Yes / Yes / Open & Yes / No / Open \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Consequences for classical Gaussian probabilities}\label{subsec:consequences}

From a probabilistic standpoint, Theorems~\ref{thm:H-delta}--\ref{thm:alpha-T} clarify exactly where closed-form extreme-value formulas can and cannot exist:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
\item \emph{Discrete-time Brownian and fractional Brownian monitoring.} Even for standard Brownian motion ($\alpha = 1$), where the continuous Pickands constant $\cH_1 = 1$ and finite-horizon expectation $\cH_1(T)$ are D-finite, differential algebraicity is lost under discrete monitoring \eqref{eq:tail-disc}: the monitoring factor $\delta \mapsto \cH_1^\delta$ satisfies no ADE on any interval, ruling out any exact closed-form continuity correction in terms of standard special functions. The same hypertranscendence holds for fractional Brownian motion at every rational Hurst index $H = \alpha/2 \in \oointerval{0}{1}\cap\Q$ (such as $H = \frac{1}{4}$ or $H = \frac{3}{4}$) and almost every irrational $H$. Only the rank-one case $\alpha = 2$ yields an explicit formula $\cH_2^\delta = \frac{1}{\delta}\operatorname{erf}(\frac{\delta}{2})$.
\item \emph{Discrete-time Gaussian queues versus continuous-time excursions.} At $\alpha = 1$, $\cP_1^{b,\delta}$ is the moment generating function at unit argument of the stationary waiting time of a discrete-time Gaussian Lindley queue; Theorem~\ref{thm:Piterbarg} proves it is hypertranscendental in the step $\delta$ (for every $b > 0$, and also when $\alpha \in \oointerval{0}{1}\cap\Q$) and fails $\Rans$ as a function of the drift $b$. In continuous time, by contrast, the Piterbarg excursion prefactor $b \mapsto \cP_\alpha^{b,\R}$ is analytic at $b = \infty$ ($\in \Ran$ on $[b_0, \infty[$) for every $\alpha \in \ocinterval{0}{2}$.
\item \emph{No simple closed-form interpolation across roughness $\alpha$.} Theorem~\ref{thm:alpha-T}(i) extends the refutation of the single formula $1/\Gamma(1/\alpha)$ \cite{Harper2017, PortierLog2026} to whole classes of functions: no D-finite special function and no solution of any first-order ADE can represent $\alpha \mapsto \cH_\alpha$ (or $\alpha \mapsto \cH_\alpha^\delta$) near $\alpha = 0$.
\end{enumerate}

\section{General Analytic and Differential-Algebraic Criteria}\label{sec:criteria}

We collect three self-contained lemmas used repeatedly in Sections~\ref{sec:H-delta}--\ref{sec:alpha-T}.

\begin{lemma}[Divergent asymptotic series exclude $\Rans$]\label{lem:rss}
Let $g \colon \oointerval{M}{\infty} \to \R$ admit an asymptotic expansion $g(x) \sim \sum_{n=0}^\infty a_n x^{-n}$ as $x \to +\infty$ whose coefficients grow faster than any geometric sequence ($\limsup_{n \to \infty} |a_n|^{1/n} = \infty$). Then $g$ is not definable in $\Rans$ (and hence not in $\Ranexp$) on $\oointerval{M}{\infty}$.
\end{lemma}

\begin{proof}
This is \cite[Proposition~10.1]{PortierStable2026}, derived directly from \cite[Section~4 and Lemma~5.2(2)]{RSS2024}: the transseries embedding of the Hardy field of germs of $\Rans$-definable functions at $+\infty$ maps $g$ to a transseries whose truncation at the first infinite ordinal is $\sum_{n=0}^\infty a_n X^{-n}$, which must converge if $g$ is definable in $\Rans$.
\end{proof}

\begin{lemma}[Hukuhara--Turrittin $L^2$-averaging criterion for D-finite functions]\label{lem:ht-l2}
Let $y \colon \oointerval{M}{\infty} \to \R$ be a nonzero D-finite function on $\oointerval{M}{\infty}$. Then there exist an integer $q \ge 1$, a real polynomial $R(X) \in \R[X]$ of degree $d \ge 0$, constants $\rho \in \R$, $m \in \Z_{\ge 0}$, $c > 0$, and an unbounded sequence $x_n \to +\infty$ such that
\begin{equation}\label{eq:ht-log}
\log |y(x_n)| = R\bigl(x_n^{1/q}\bigr) + \rho \log x_n + m \log\log x_n + O(1) \qquad (n \to \infty).
\end{equation}
In particular, if $y(x) > 0$ satisfies $c_1 x^\gamma \le -\log y(x) \le c_2 x^\gamma$ for constants $0 < c_1 \le c_2$ and all large $x$, then necessarily $\gamma = d/q \in \Q_{>0}$. Likewise, for a nonzero D-finite function on $\oointerval{0}{\alpha_0}$, substituting $x = 1/\alpha$ shows that $-\log |y(\alpha)|$ cannot be asymptotic to $\alpha^{-1}\log(1/\alpha)$ as $\alpha \downarrow 0$.
\end{lemma}

\begin{proof}
By the Hukuhara--Turrittin theorem \cite{Sibuya1990}, on a sector containing $\oointerval{M}{\infty}$, $y(x)$ is a finite nonzero linear combination of fundamental solutions $e^{Q_j(x^{1/q})} x^{\rho_j} (\log x)^{m_j} \hat{h}_j(x^{-1/q})$ with polynomials $Q_j \in \C[X]$. Selecting those terms maximizing first $\Re Q_j(x^{1/q})$ (which defines a common real polynomial $R(x^{1/q})$), then $\Re \rho_j = \rho$, and then $m_j = m$, we obtain
\[
y(x) = e^{R(x^{1/q})} x^\rho (\log x)^m \bigl(S(x^{1/q}) + o(1)\bigr), \qquad
S(u) \triangleq \sum_{\ell=1}^s c_\ell e^{i\Theta_\ell(u) + i\beta_\ell \log u},
\]
where $c_\ell \in \C\setminus\{0\}$, $\Theta_\ell \in \R[u]$ has $\Theta_\ell(0) = 0$, $\beta_\ell \in \R$, and the pairs $(\Theta_\ell, \beta_\ell)$ are pairwise distinct. Group terms sharing the same polynomial $\Theta_r$: for $u \in [U, U + \sqrt{U}]$, $\log u = \log U + O(U^{-1/2})$, so $S(u) = \sum_r A_r(U) e^{i\Theta_r(u)} + O(U^{-1/2})$ with $A_r(U) = \sum_{\ell \in G_r} c_\ell e^{i\beta_\ell \log U}$. By orthogonality of $v \mapsto e^{i\beta_\ell v}$ on $[V, 2V]$, $\frac{1}{V}\int_V^{2V} |A_r(e^v)|^2\dd v \to \sum_{\ell \in G_r}|c_\ell|^2 > 0$, so there exist $U_n \to \infty$ and $\delta > 0$ with $\sum_r |A_r(U_n)|^2 \ge \delta^2$. For distinct polynomials $\Theta_{r_1} \neq \Theta_{r_2}$, $(\Theta_{r_1} - \Theta_{r_2})'$ is monotone and bounded below in modulus by $c_0 > 0$ on $[U_n, U_n + \sqrt{U_n}]$ for large $n$, so one integration by parts yields $\frac{1}{\sqrt{U_n}}\int_{U_n}^{U_n + \sqrt{U_n}} e^{i(\Theta_{r_1}(u) - \Theta_{r_2}(u))}\dd u = O(U_n^{-1/2})$. Hence $\frac{1}{\sqrt{U_n}}\int_{U_n}^{U_n+\sqrt{U_n}} |S(u)|^2\dd u = \sum_r |A_r(U_n)|^2 + O(U_n^{-1/2}) \ge \delta^2/2$ for all large $n$. Picking $u_n \in [U_n, U_n + \sqrt{U_n}]$ with $|S(u_n)| \ge \delta/2$ and setting $x_n = u_n^q$ yields \eqref{eq:ht-log}. The last two claims follow immediately because $\deg R / q \in \Q_{\ge 0}$ while $\alpha^{-1}\log(1/\alpha)$ lies strictly between $\alpha^{-1}$ and $\alpha^{-r}$ for every rational $r > 1$.
\end{proof}

\begin{lemma}[Differential transcendence of a family of lattice sums]\label{lem:li-half}
For $b \ge 0$, put $m \triangleq \frac{(1+b)^2}{4}$ and
\begin{equation}\label{eq:Lambda-b}
\Lambda_b(\delta) \triangleq \frac{1}{2\sqrt{\pi\delta}}\,\Li_{1/2}\bigl(e^{-m\delta}\bigr) - b\sum_{k=1}^\infty e^{-bk\delta}\,\Phi\Bigl((1-b)\sqrt{\frac{k\delta}{2}}\Bigr), \qquad \delta > 0,
\end{equation}
where $\Li_{1/2}(z) \triangleq \sum_{k=1}^\infty k^{-1/2} z^k$. Then $\Lambda_b \notin \DA(I)$ for every nonempty open interval $I \subset \oointerval{0}{\infty}$. In particular ($b = 0$), $\Li_{1/2}$ is differentially transcendental on every open subinterval of $\oointerval{0}{1}$.
\end{lemma}

\begin{proof}
The idea is that $\Lambda_b$ has infinitely many branch points on the imaginary axis, and that turning around finitely many of them adds to $\Lambda_b$ enough free parameters to violate any given ADE. Put $\kappa \triangleq \frac{1-b}{2}$, so that $m = b + \kappa^2$. Square roots are principal for $\delta > 0$.

\emph{Expansion over the branch points.} For $w > 0$, the Lindel\"of--Wirtinger formula reads
\[
\Li_{1/2}(e^{-w}) = \zeta\Bigl(\frac{1}{2}\Bigr) + \sqrt{\frac{\pi}{w}} + \sqrt{\pi}\sum_{n \in \Z\setminus\{0\}}\bigl[(w + 2\pi i n)^{-1/2} - (2\pi i n)^{-1/2}\bigr].
\]
For $b > 0$, the function $f(s) \triangleq e^{-bs}\Phi((1-b)\sqrt{s/2})$ has Laplace transform $\int_0^\infty e^{-ps}f(s)\dd s = \frac{1}{2(p+b)}\bigl(1 + \kappa(p+m)^{-1/2}\bigr)$ for $\Re p \ge 0$. Since $f$ is integrable and of bounded variation on $\cointerval{0}{\infty}$ with $f(0) = \frac{1}{2}$, the Poisson summation formula (with symmetric partial sums) gives
\[
\frac{1}{4} + \sum_{k=1}^\infty f(k\delta) = \sum_{n \in \Z}\frac{1}{2(b\delta + 2\pi i n)}\Bigl(1 + \kappa\sqrt{\delta}\,(m\delta + 2\pi i n)^{-1/2}\Bigr),
\]
where $\sum_{n \in \Z}\frac{1}{2(b\delta + 2\pi i n)} = \frac{1}{4}\coth\frac{b\delta}{2}$. Inserting both formulas in \eqref{eq:Lambda-b} yields, for every $b \ge 0$,
\begin{equation}\label{eq:Lambda-branch}
\Lambda_b(\delta) = A_b(\delta) + \frac{1}{2\sqrt{\delta}}\sum_{n \in \Z\setminus\{0\}}\Bigl[\frac{1}{\sqrt{m\delta + 2\pi i n}}\Bigl(1 - \frac{b\kappa\delta}{b\delta + 2\pi i n}\Bigr) - \frac{1}{\sqrt{2\pi i n}}\Bigr],
\end{equation}
where $A_b$ is a linear combination of $1$, $\delta^{-1/2}$, $\delta^{-1}$, and $\coth\frac{b\delta}{2}$ (the last one only for $b > 0$).

\emph{Monodromy.} The bracket in \eqref{eq:Lambda-branch} is $O(|n|^{-3/2})$ locally uniformly in $\delta$, so $\Lambda_b$ continues analytically along every path in $\C$ that avoids $0$, the points $\delta_n \triangleq -2\pi i n/m$, and, for $b > 0$, the points $-2\pi i n/b$ ($n \neq 0$). A path that starts at $\delta_0 \in I$, turns once around $\delta_n$ on a small circle, and returns along the same way changes the sign of $(m\delta + 2\pi i n)^{-1/2}$ and leaves all other terms unchanged. It therefore replaces $\Lambda_b(\delta)$ by $\Lambda_b(\delta) - U(\delta, \zeta_n)$ near $\delta_0$, where $\zeta_n \triangleq (2\pi i n)^{-1/2}$ and
\[
U(\delta, \zeta) \triangleq \frac{\zeta}{\sqrt{\delta}}\,(1 + m\delta\zeta^2)^{-1/2}\Bigl(1 - \frac{b\kappa\delta\zeta^2}{1 + b\delta\zeta^2}\Bigr).
\]
Suppose that $P(\delta, \Lambda_b, \dots, \Lambda_b^{(M)}) = 0$ on $I$ with $P \in \C[X, Y_0, \dots, Y_M]\setminus\{0\}$. Fix $\delta_0 \in I$ and put $F_j(\zeta) \triangleq \partial_\delta^j U(\delta_0, \zeta)$, which is holomorphic on a disk $|\zeta| < \rho$. Since analytic continuation preserves the equation, turning successively around $\delta_{n_1}, \dots, \delta_{n_{M+1}}$ for distinct $n_r \ge 1$ gives
\begin{equation}\label{eq:branch-relation}
P\Bigl(\delta_0,\; \Lambda_b(\delta_0) - \sum_{r=1}^{M+1}F_0(\zeta_r),\; \dots,\; \Lambda_b^{(M)}(\delta_0) - \sum_{r=1}^{M+1}F_M(\zeta_r)\Bigr) = 0
\end{equation}
at $(\zeta_1, \dots, \zeta_{M+1}) = (\zeta_{n_1}, \dots, \zeta_{n_{M+1}})$. As $\zeta_n \to 0$, the one-variable identity theorem, applied successively in each variable, shows that \eqref{eq:branch-relation} holds for all $|\zeta_r| < \rho$.

\emph{Independence.} The derivatives $F_0', \dots, F_M'$ are linearly independent. Indeed, if $\sum_j c_j F_j' = 0$, then $\sum_j c_j F_j$ is constant, hence zero because $F_j(0) = 0$. At $\zeta_*$ with $1 + m\delta_0\zeta_*^2 = 0$, the last factor of $U(\delta_0, \cdot)$ equals $1 + \frac{b\kappa}{m-b} = \frac{1+b}{1-b}$ if $b \neq 1$ and $1$ if $b = 1$, so it is finite and nonzero. By Leibniz' rule, $F_j$ is of exact order $(1 + m\delta_0\zeta^2)^{-1/2-j}$ as $\zeta \to \zeta_*$. These orders are distinct, so $c_0 = \dots = c_M = 0$. Consequently $\det(F_j'(\zeta_r))_{0 \le j \le M,\, 1 \le r \le M+1}$ does not vanish identically, and by the inverse function theorem the image of $(\zeta_1, \dots, \zeta_{M+1}) \mapsto (\sum_r F_j(\zeta_r))_{0 \le j \le M}$ contains a nonempty open subset of $\C^{M+1}$. Then \eqref{eq:branch-relation} gives $P(\delta_0, Y_0, \dots, Y_M) \equiv 0$ for every $\delta_0 \in I$, so $P = 0$, a contradiction.

For $b = 0$, $\Lambda_0(\delta) = \frac{1}{2\sqrt{\pi\delta}}\Li_{1/2}(e^{-\delta/4})$, and $\DA$ is closed under products and composition, which gives the last claim.
\end{proof}

\section{Discrete Pickands Constants: Proof of Theorem~\ref{thm:H-delta}}\label{sec:H-delta}

\subsection{The cases \texorpdfstring{$\alpha = 2$}{alpha = 2} and \texorpdfstring{$\alpha = 1$}{alpha = 1}, and o-minimal non-definability}\label{subsec:H-12}

At $\alpha = 2$, $B_2(t) = t Z_0$ ($Z_0 \sim \mathcal{N}(0, 1)$), so $k \mapsto X_2(k\delta) = \sqrt{2}\,k\delta Z_0 - k^2\delta^2$ is concave in $k$: if $Z_0 \le \delta/\sqrt{2}$ then $X_2(k\delta) \le X_2(\delta) \le 0$ for all $k \ge 1$, whereas if $Z_0 > \delta/\sqrt{2}$ then $X_2(\delta) > 0$. Thus $\min(1, \sup_{k \ge 1} e^{X_2(k\delta)}) = \min(1, e^{X_2(\delta)})$ almost surely, giving
\[
\cH_2^\delta = \frac{1}{\delta}\bigl(1 - 2\bar{\Phi}(\delta/\sqrt{2})\bigr) = \frac{1}{\delta}\operatorname{erf}\!\Bigl(\frac{\delta}{2}\Bigr).
\]
This function satisfies the second-order linear ODE $\delta y'' + (2 + \frac{\delta^2}{2})y' + \frac{\delta}{2} y = 0$ (hence is D-finite and in $\cE \subset \DA$). However, at $\delta \to +\infty$, $e^{\delta^2/4}\delta(1 - \delta\cH_2^\delta) = 2 e^{\delta^2/4}\delta\bar{\Phi}(\delta/\sqrt{2}) \sim \frac{2}{\sqrt{\pi}}\sum_{n=0}^\infty (-1)^n (2n-1)!!\, 2^{n}\delta^{-2n}$ has factorially divergent coefficients, so $\delta \mapsto \cH_2^\delta \notin \Rans$ on $\oointerval{M}{\infty}$ by Lemma~\ref{lem:rss}. This proves Theorem~\ref{thm:H-delta}(i).

At $\alpha = 1$, $X_1(k\delta)$ is a Gaussian random walk with increments $\mathcal{N}(-\delta, 2\delta)$, and Spitzer's identity gives \cite{BisewskiJasnovidov2025}
\[
h(\delta) \triangleq \log\bigl(\delta\cH_1^\delta\bigr) = -2\sum_{k=1}^\infty \frac{1}{k}\,\bar{\Phi}\Bigl(\sqrt{\frac{k\delta}{2}}\Bigr), \qquad \delta > 0.
\]
Differentiating term by term (justified by normal convergence on $\cointerval{\delta_0}{\infty}$) gives
\[
h'(\delta) = \sum_{k=1}^\infty \frac{2}{k}\cdot\frac{1}{\sqrt{2\pi}} e^{-k\delta/4}\cdot \frac{\sqrt{k}}{2\sqrt{2\delta}}
= \frac{1}{2\sqrt{\pi\delta}}\,\Li_{1/2}\bigl(e^{-\delta/4}\bigr).
\]
This is the function $\Lambda_0$ of Lemma~\ref{lem:li-half}. If $\delta \mapsto \cH_1^\delta \in \DA(I)$ on some open interval $I \subset \oointerval{0}{\infty}$, then $\Lambda_0(\delta) = h'(\delta) = \frac{1}{\delta} + \frac{(\cH_1^\delta)'}{\cH_1^\delta} \in \DA(I)$, contradicting Lemma~\ref{lem:li-half}. This proves Theorem~\ref{thm:H-delta}(ii).

For general $\alpha \in \ocinterval{0}{2}$, put $t \triangleq \frac{1}{4}\delta^\alpha$ and $F(t) \triangleq 1 - \delta\cH_\alpha^\delta = \EE[\min(1, \sup_{k \ge 1} e^{X_\alpha(k\delta)})]$ (by discrete telescoping, Lemma~\ref{lem:cauchy} below). Since $\EE[\min(1, e^{X_\alpha(k\delta)})] = 2\bar{\Phi}(\sqrt{2t}\,k^{\alpha/2})$, Bonferroni bounds give
\begin{equation}\label{eq:F-lead}
F(t) = 2\bar{\Phi}(\sqrt{2t}) + O\bigl(e^{-2^\alpha t}\bigr) \qquad (t \to +\infty).
\end{equation}
Since $e^t \sqrt{t}\,F(t) = 2 e^t \sqrt{t}\,\bar{\Phi}(\sqrt{2t}) + O(e^{-(2^\alpha - 1)t})$ shares the exact factorially divergent asymptotic series $\sqrt{1/\pi}\sum_{n=0}^\infty (-1)^n (2n-1)!!/(2t)^n$ of $2e^t\sqrt{t}\bar{\Phi}(\sqrt{2t})$ in $t^{-1}$ (and $t = \frac{1}{4}\delta^\alpha$ is definable in $\Ranexp$), Lemma~\ref{lem:rss} implies $\delta \mapsto \cH_\alpha^\delta \notin \Rans$ on $\oointerval{M}{\infty}$ for every $\alpha \in \ocinterval{0}{2}$. Furthermore, if $\alpha \in \oointerval{0}{2}\setminus\Q$, then $y(\delta) = 1 - \delta\cH_\alpha^\delta$ satisfies $-\log y(\delta) = \frac{1}{4}\delta^\alpha + O(\log\delta)$ as $\delta \to \infty$, so Lemma~\ref{lem:ht-l2} immediately implies that $\delta \mapsto \cH_\alpha^\delta$ is not D-finite on $\oointerval{M}{\infty}$ for any irrational $\alpha \in \oointerval{0}{2}\setminus\Q$. This proves Theorem~\ref{thm:H-delta}(iv).

\subsection{One-sided telescoping, adaptive Cauchy bounds, and orthant transseries}\label{subsec:H-setup}

We now prove Theorem~\ref{thm:H-delta}(iii) for all $\alpha \in \oointerval{0}{2}\setminus\{1\}$. Put $t \triangleq \frac{1}{4}\delta^\alpha$, $\mathbf{Z}_n \triangleq (B_\alpha(1), \dots, B_\alpha(n))^\top \sim \mathcal{N}(\mathbf{0}, \boldsymbol{\Sigma}_n)$ with $(\boldsymbol{\Sigma}_n)_{ij} = \frac{1}{2}(i^\alpha + j^\alpha - |i - j|^\alpha)$, $\mathbf{a}_n \triangleq (1^\alpha, \dots, n^\alpha)^\top$, and $X_j(t) \triangleq 2\sqrt{2t}\,Z_j - 4t j^\alpha$. Define the one-sided approximants ($G_0 \equiv 0$)
\begin{equation}\label{eq:Gn-def}
G_n(t) \triangleq \EE\Bigl[\min\Bigl(1,\, \max_{1 \le j \le n} e^{X_j(t)}\Bigr)\Bigr], \qquad
\Delta_k(t) \triangleq G_k(t) - G_{k-1}(t).
\end{equation}
Notice that all pairwise distances $|i - j|$ appearing in $\boldsymbol{\Sigma}_{p-1}$ are at most $p - 2 < p$, so every entry of $\boldsymbol{\Sigma}_{p-1}$ and $\mathbf{a}_{p-1}$ belongs to the field $\FF_{p-1} \triangleq \Q(1^\alpha, 2^\alpha, \dots, (p-1)^\alpha)$.

\begin{lemma}[One-sided telescoping and adaptive Cauchy derivative bound]\label{lem:cauchy}
For every $\alpha \in \oointerval{0}{2}$, $F(t) = 1 - \delta\cH_\alpha^\delta = \sum_{k=1}^\infty \Delta_k(t)$ is $C^\infty$ on $\oointerval{0}{\infty}$, and for every integer $N \ge 4$, every $j \ge 0$, and every $\varepsilon \in \oointerval{0}{1/2}$,
\begin{equation}\label{eq:cauchy-bound}
\bigl|(F - G_N)^{(j)}(t)\bigr| \le \sum_{k=N+1}^\infty |\Delta_k^{(j)}(t)| = O_{N,j,\varepsilon}\bigl(e^{-(1-\varepsilon)(N+1)^\alpha t}\bigr) \qquad (t \to +\infty).
\end{equation}
\end{lemma}

\begin{proof}
The telescoping identity $1 - \delta\cH_\alpha^\delta = \lim_{n\to\infty} G_n(t) = \sum_{k=1}^\infty \Delta_k(t)$ follows by tilting $\max_{1 \le j \le n} e^{X_\alpha(j\delta)}$ by $e^{X_\alpha(\delta)}$ (as in \cite[Lemma~3.3]{PortierSmall2026}). Substituting $\mathbf{Z}_k = \sqrt{2t}\,\mathbf{u}$ gives $X_j(t) = 4t(u_j - j^\alpha)$ and
\[
\Delta_k(t) = \frac{(2t)^{k/2}}{(2\pi)^{k/2}\sqrt{\det\boldsymbol{\Sigma}_k}}
\int_{E_k} \Bigl(\min\bigl(1, e^{4t(u_k - k^\alpha)}\bigr) - \max_{1 \le j < k}\min\bigl(1, e^{4t(u_j - j^\alpha)}\bigr)\Bigr) e^{-t\,\mathbf{u}^\top\boldsymbol{\Sigma}_k^{-1}\mathbf{u}}\dd\mathbf{u},
\]
where $E_k \triangleq \{\mathbf{u} \in \R^k : u_k - k^\alpha > \max_{1 \le j < k}(u_j - j^\alpha) \text{ and } \max_{1 \le j < k}(u_j - j^\alpha) < 0\}$ is independent of $t$. Splitting $E_k$ into $E_k^+ = E_k \cap \{u_k \ge k^\alpha\}$ and $E_k^- = E_k \cap \{u_k < k^\alpha\}$ and subdividing by $\arg\max_{j<k}(u_j - j^\alpha)$ yields a holomorphic extension $\Delta_k(z)$ to $\{\Re z > 0\}$. For $\Re z > 0$, $|1 - e^{4z(u_m - m^\alpha)}| \le 2$ on $E_k^+$ and $|e^{4z(u_k - k^\alpha)} - e^{4z(u_m - m^\alpha)}| \le 2 e^{4(\Re z)(u_k - k^\alpha)}$ on $E_k^-$, whence
\[
|\Delta_k(z)| \le 2\Bigl(\frac{|z|}{\Re z}\Bigr)^{k/2}\Bigl(\PP(X_k(\Re z) \ge 0) + \EE\bigl[e^{X_k(\Re z)}\ind{X_k(\Re z) < 0}\bigr]\Bigr)
\le 4\Bigl(1 + \Bigl(\frac{\Im z}{\Re z}\Bigr)^2\Bigr)^{k/4} e^{-k^\alpha \Re z}.
\]
For $k \ge 4$ and $t > 0$, apply Cauchy's integral formula on the adaptive circle $|z - t| = r_k \triangleq \frac{\varepsilon t}{\sqrt{k}}$. On this circle, $\Re z \ge (1 - \varepsilon)t$ and $|\Im z|/\Re z \le 2\varepsilon/\sqrt{k}$, so $(1 + (\Im z/\Re z)^2)^{k/4} \le e^{\varepsilon^2}$. Hence
\[
|\Delta_k^{(j)}(t)| \le \frac{j!}{r_k^j}\sup_{|z-t|=r_k}|\Delta_k(z)|
\le 4 e^{\varepsilon^2} j!\,\varepsilon^{-j}\,k^{j/2}\,t^{-j}\,e^{-(1-\varepsilon) k^\alpha t}.
\]
Because $\sum_{k=1}^\infty k^{j/2} e^{-(1-\varepsilon)k^\alpha t}$ converges uniformly on $\cointerval{t_0}{\infty}$ for every $t_0 > 0$, $F = \sum_{k=1}^\infty \Delta_k$ is $C^\infty$ and \eqref{eq:cauchy-bound} holds.
\end{proof}

\begin{lemma}[D-finiteness and exponent field of $G_n(t)$]\label{lem:orthants}
For every $n \ge 1$, $G_n(t)$ is D-finite on $\oointerval{0}{\infty}$, and its exact Hukuhara--Turrittin transseries as $t \to +\infty$ has the form
\begin{equation}\label{eq:Gn-trans}
G_n(t) \sim \sum_{\mu \in E_n} e^{-\mu t} \sum_{r = r_0(\mu)}^\infty c_{\mu, r}\,t^{-r/2}
\end{equation}
(no logarithmic terms, half-integer powers of $t$), where $E_n \subset \FF_n \cap \cointerval{0}{\infty}$ is finite.
\end{lemma}

\begin{proof}
Partitioning $\R^n$ into $\{\max_{1 \le j \le n} X_j \ge 0\}$ and the $n$ cones $\{X_m < 0,\, X_m \ge X_j\ (\forall j \neq m)\}$ and tilting the $m$-th cone by $e^{X_m(t)}$ (under which $\mathbf{Z}_n - 2\sqrt{2t}\,\boldsymbol{\Sigma}_n \mathbf{e}_m \sim \mathcal{N}(\mathbf{0}, \boldsymbol{\Sigma}_n)$ and the cone constraints become $\tilde{Z}_m < -\sqrt{2t}\,m^\alpha$ and $\tilde{Z}_j - \tilde{Z}_m \le \sqrt{2t}\,|j - m|^\alpha$), we write $G_n(t)$ as $1$ minus/plus a finite sum of $n$-dimensional orthant probabilities $\Phi_n(\sqrt{2t}\,\tilde{\mathbf{a}}; \tilde{\boldsymbol{\Sigma}})$ with $\tilde{\mathbf{a}} \in \FF_n^n$ and positive-definite $\tilde{\boldsymbol{\Sigma}} \in \FF_n^{n\times n}$.

We show by induction on $d \ge 1$ that for any subfield $\FF \subset \R$, $\mathbf{a} \in \FF^d$, and positive-definite $\boldsymbol{\Sigma} \in \FF^{d\times d}$, $f(t) = \Phi_d(\sqrt{2t}\,\mathbf{a}; \boldsymbol{\Sigma})$ is D-finite with transseries of the form \eqref{eq:Gn-trans} whose exponents are all of the form $\mathbf{a}_T^\top \boldsymbol{\Sigma}_T^{-1}\mathbf{a}_T \in \FF \cap \cointerval{0}{\infty}$ ($T \subset \{1, \dots, d\}$). For $d = 1$, $\Phi(\sqrt{2t}\,a/\sigma)$ is D-finite with exponents $\{0, a^2/\sigma^2\} \subset \FF$ and no $\log t$. For $d \ge 2$, differentiating under the integral gives
\[
f'(t) = \sum_{i=1}^d \frac{a_i}{2\sqrt{\pi\Sigma_{ii} t}}\,e^{-(a_i^2/\Sigma_{ii})t}\,
\Phi_{d-1}\bigl(\sqrt{2t}\,\mathbf{a}_i^{\mathrm{cond}};\, \boldsymbol{\Sigma}_i^{\mathrm{cond}}\bigr),
\]
where $\mathbf{a}_i^{\mathrm{cond}} = \mathbf{a}_{-i} - \frac{a_i}{\Sigma_{ii}}\boldsymbol{\Sigma}_{-i,i} \in \FF^{d-1}$ and $\boldsymbol{\Sigma}_i^{\mathrm{cond}} = \boldsymbol{\Sigma}_{-i,-i} - \frac{1}{\Sigma_{ii}}\boldsymbol{\Sigma}_{-i,i}\boldsymbol{\Sigma}_{i,-i} \in \FF^{(d-1)\times(d-1)}$. Every nonzero summand has $a_i \neq 0$, hence $a_i^2/\Sigma_{ii} > 0$. By the induction hypothesis and the Schur complement identity, $f'(t)$ is D-finite with strictly positive exponents $\mathbf{a}_{U\cup\{i\}}^\top \boldsymbol{\Sigma}_{U\cup\{i\}}^{-1}\mathbf{a}_{U\cup\{i\}} \in \FF$ and half-integer powers of $t$ (no $\log t$). Integrating $f(t) = f(\infty) - \int_t^\infty f'(s)\dd s$ preserves D-finiteness, introduces no $\log t$ (since all exponents of $f'$ are strictly positive), and adds at most the exponent $0 \in \FF$.
\end{proof}

\subsection{Exact rates \texorpdfstring{$\lambda_k$}{lambda\_k}, strict separation, and Galois escape}\label{subsec:H-rates}

For each $k \ge 1$, define the convex quadratic program
\begin{equation}\label{eq:lambda-k}
\lambda_k \triangleq \min\bigl\{\mathbf{u}^\top \boldsymbol{\Sigma}_k^{-1}\mathbf{u} : u_k \ge k^\alpha,\; u_j \le j^\alpha\ (1 \le j \le k - 1)\bigr\}.
\end{equation}
Dropping the constraints $u_j \le j^\alpha$ gives $\lambda_k \ge (k^\alpha)^2/\Sigma_{kk} = k^\alpha$. The unique minimizer $\mathbf{u}^*$ has an active set $T_k = S_k \cup \{k\}$ ($S_k \subset \{1, \dots, k-1\}$) necessarily containing $k$ with strict KKT multiplier $\mu_k^* > 0$ (otherwise $\mathbf{0}$ would be the unconstrained minimizer, contradicting $u_k \ge k^\alpha$), and $\lambda_k = \mathbf{a}_{T_k}^\top \boldsymbol{\Sigma}_{T_k}^{-1}\mathbf{a}_{T_k}$.

\begin{lemma}[Exact leading exponent of $\Delta_k$]\label{lem:rate-delta}
For every $\alpha \in \oointerval{0}{2}$ and every $k \ge 1$, the exact Hukuhara--Turrittin transseries of $\Delta_k(t) = G_k(t) - G_{k-1}(t)$ has smallest exponent $\lambda_k$, with leading term $c_k t^{-\gamma_k} e^{-\lambda_k t}$ for some $c_k > 0$ and $\gamma_k \in \frac{1}{2}\Z$.
\end{lemma}

\begin{proof}
Write $\Delta_k(t) = I_k^+(t) + I_k^-(t)$ corresponding to $E_k^+ = E_k \cap \{u_k \ge k^\alpha\}$ and $E_k^- = E_k \cap \{u_k < k^\alpha\}$. On $E_k^+$, $\mathbf{u}$ is feasible for \eqref{eq:lambda-k}, so $\mathbf{u}^\top \boldsymbol{\Sigma}_k^{-1}\mathbf{u} \ge \lambda_k$, yielding $I_k^+(t) \le C t^{k/2} e^{-\lambda_k t}$. For the lower bound, expand $(\mathbf{u}^* + \mathbf{v})^\top \boldsymbol{\Sigma}_k^{-1}(\mathbf{u}^* + \mathbf{v}) = \lambda_k + 2(\boldsymbol{\mu}^*)^\top\mathbf{v} + \mathbf{v}^\top\boldsymbol{\Sigma}_k^{-1}\mathbf{v}$ on the box $v_k \in [t^{-1}, 2t^{-1}]$, $v_j \in [-2t^{-1}, -t^{-1}]$ ($j \in S_k$), and $|v_j| \le t^{-1/2}$ ($j \notin T_k$); for large $t$, this box lies inside $E_k^+$, the integrand is at least $1 - e^{-4}$, and its Gaussian measure is at least $c_k' t^{-|T_k|/2} e^{-\lambda_k t}$ ($c_k' > 0$). On $E_k^-$, the effective exponent is $Q_A(\mathbf{u}) = \mathbf{u}^\top\boldsymbol{\Sigma}_k^{-1}\mathbf{u} - 4(u_k - k^\alpha)$. Setting $v_j \triangleq 2\Sigma_{jk} - u_j$ gives $\mathbf{v}^\top\boldsymbol{\Sigma}_k^{-1}\mathbf{v} = Q_A(\mathbf{u})$, $v_k \ge k^\alpha$, and $v_k - v_j \le (k - j)^\alpha$ ($j < k$). Then the time-reversed vector $w_k \triangleq v_k$, $w_{k-j} \triangleq v_k - v_j$ satisfies $\mathbf{w}^\top\boldsymbol{\Sigma}_k^{-1}\mathbf{w} = \mathbf{v}^\top\boldsymbol{\Sigma}_k^{-1}\mathbf{v}$ (since $(B_\alpha(k) - B_\alpha(k - m))_{m=1}^k$ has covariance $\boldsymbol{\Sigma}_k$) and is feasible for \eqref{eq:lambda-k}. Thus $\min_{E_k^-} Q_A = \lambda_k$ identically, giving $I_k^-(t) \le C t^{k/2} e^{-\lambda_k t}$. Combining $c_k' t^{-|T_k|/2} e^{-\lambda_k t} \le \Delta_k(t) \le 2C t^{k/2} e^{-\lambda_k t}$ with Lemma~\ref{lem:orthants} forces the exact transseries of $\Delta_k$ to start at $e^{-\lambda_k t}$ with a strictly positive coefficient.
\end{proof}

\begin{lemma}[Strict separation $\lambda_k > \lambda_p$ for $k > p$]\label{lem:separation}
For every $\alpha \in \oointerval{0}{2}\setminus\{1\}$, there exists an integer $K_\alpha \ge 1$ such that $\lambda_k > \lambda_p$ strictly for all $k > p \ge K_\alpha$.
\end{lemma}

\begin{proof}
\emph{Case 1: $\alpha \in \oointerval{0}{1}$.} The unconstrained minimizer of $\mathbf{u}^\top\boldsymbol{\Sigma}_k^{-1}\mathbf{u}$ subject only to $u_k = k^\alpha$ has coordinates $u_j = \frac{\Sigma_{jk}}{\Sigma_{kk}} k^\alpha = \frac{1}{2}(k^\alpha + j^\alpha - (k-j)^\alpha) < j^\alpha$ strictly for every $1 \le j < k$, because $k^\alpha < j^\alpha + (k-j)^\alpha$. Hence $S_k = \emptyset$ and $\lambda_k = k^\alpha$, which is strictly increasing for all $k \ge 1$ ($K_\alpha = 1$).

\emph{Case 2: $\alpha \in \oointerval{1}{2}$.} Put $H = \alpha/2 \in \oointerval{1/2}{1}$ and $x = \alpha - 1 = 2H - 1 \in \oointerval{0}{1}$. By self-similarity of $B_\alpha$, $\lambda_k = k^\alpha L_k$, where in the reproducing kernel Hilbert space (RKHS) $\mathcal{H}([0, 1])$ of $B_\alpha$ on $[0, 1]$,
\[
L_k = \min\bigl\{\|h\|_{\mathcal{H}([0,1])}^2 : h(1) \ge 1,\; h(j/k) \le (j/k)^\alpha\ (1 \le j < k)\bigr\}
\le L_\infty \triangleq \|t^\alpha\|_{\mathcal{H}([0,1])}^2.
\]
Using the Molchan--Golosov kernel $K_H(t, s) = c_H s^{\frac{1}{2}-H}\int_s^t u^{H-\frac{1}{2}}(u - s)^{H-\frac{3}{2}}\dd u$ (with $c_H^2 = H(2H-1)/B(2-2H, H-\frac{1}{2})$), direct differentiation shows $t^{2H} = \int_0^t K_H(t, s)\,g(s)\dd s$ for $g(s) = A s^{H-\frac{1}{2}}$ with $A = 2H(H-\frac{1}{2})/c_H$, whence
\[
L_\infty = \int_0^1 g(s)^2\dd s = \Bigl(H - \frac{1}{2}\Bigr)B\Bigl(2 - 2H,\, H - \frac{1}{2}\Bigr)
= \frac{\Gamma(2 - \alpha)\,\Gamma\bigl(\frac{\alpha+1}{2}\bigr)}{\Gamma\bigl(\frac{3-\alpha}{2}\bigr)}.
\]
The continuous dual weight $\rho$ satisfying $H(2H-1)\int_0^1 |s - u|^{2H-2}\rho(u)\dd u = 2H s^{2H-1}$ on $\oointerval{0}{1}$ (equivalently $\int_0^1 \rho(u)\dd_u K_H(u, s) = g(s)$) is found by Abel inversion:
\[
\rho(u) = C\Bigl[u^{\frac{1}{2}-H}(1-u)^{\frac{1}{2}-H} - (2H-1)\int_u^1 (1-t)^{\frac{1}{2}-H} t^{-H-\frac{1}{2}}\dd t\Bigr], \qquad
C \triangleq \frac{\Gamma(2 - 2H)}{\Gamma(\frac{3}{2} - H)^2}.
\]
Differentiating gives the one-term identity
\begin{equation}\label{eq:rho-prime}
\rho'(u) = C\Bigl(H - \frac{1}{2}\Bigr)\bigl(u(1-u)\bigr)^{-H-\frac{1}{2}} > 0 \qquad (u \in \oointerval{0}{1}),
\end{equation}
so $\rho$ is strictly increasing on $\oointerval{0}{1}$, with $\rho(\frac{1}{2}) = 1$ and $\rho(u) + \rho(1-u) = 2$.

Let $\bar{\rho}_k$ be the piecewise-constant cell average $\bar{\rho}_j = k\int_{I_j}\rho(u)\dd u$ on $I_j = [\frac{j-1}{k}, \frac{j}{k}]$ ($1 \le j \le k$). Then $\bar{\rho}_1 < \bar{\rho}_2 < \dots < \bar{\rho}_k$ and $\bar{\rho}_k > 1 > 0$. Setting $\mu_j \triangleq \bar{\rho}_j - \bar{\rho}_{j+1} < 0$ ($j < k$) and $\mu_k \triangleq \bar{\rho}_k > 0$ yields a feasible dual vector for $L_k$ (since $\sum_{j=1}^k \mu_j B_\alpha(j/k) = \int_0^1 \bar{\rho}_k(u)\dd B_\alpha(u)$). By quadratic duality around the continuous optimum $\rho$, putting $\eta_k \triangleq \rho - \bar{\rho}_k$,
\[
L_\infty - L_k \le \|\eta_k\|_{\mathcal{H}^*([0,1])}^2 = H(2H-1)\sum_{i,j=1}^k C_{ij}, \qquad
C_{ij} \triangleq \int_{I_i}\int_{I_j} |u - v|^{2H-2}\eta_k(u)\eta_k(v)\dd u\dd v.
\]
On each cell $I_j$, the antiderivative $E_j(u) \triangleq \int_{(j-1)/k}^u \eta_k(s)\dd s$ vanishes at both endpoints and satisfies $E_j(u) \le 0$ everywhere (since $\rho$ is strictly increasing). For every $i \neq j$, integrating by parts once in $u$ and once in $v$ gives
\[
C_{ij} = -(2 - \alpha)(3 - \alpha)\int_{I_i}\int_{I_j} |u - v|^{\alpha - 4}\,E_i(u) E_j(v)\dd u\dd v \le 0.
\]
Dropping all negative off-diagonal terms yields $L_\infty - L_k \le H(2H-1)\sum_{j=1}^k C_{jj}$. By symmetry $C_{k+1-j, k+1-j} = C_{jj}$, scaling $u = \frac{j-1+y}{k}$ on the left half $1 \le j \le \lfloor k/2\rfloor$, and dominated convergence (using $(1 - u)^{-H-1/2} \le 2^{H+1/2}$ on $[0, \frac{1}{2}]$ and $\sum_{j=2}^\infty (j-1)^{-2H-1} < \infty$), we obtain
\[
\limsup_{k \to \infty} k\Bigl(1 - \frac{L_k}{L_\infty}\Bigr) \le \frac{\mathrm{pref}(\alpha)}{L_\infty}\Bigl(D_1(\alpha) + \sum_{j=2}^\infty D_j(\alpha)\Bigr),
\]
where $\frac{\mathrm{pref}(\alpha)}{L_\infty} = \frac{(1+x)\,x\,\Gamma(1-x)}{\Gamma(1-x/2)^3\Gamma(1+x/2)}$ and $D_j(\alpha) = \iint_{[0,1]^2} (|u - v|^{x-1} - 1) f_j(u) f_j(v)\dd u\dd v$ with $f_j(u) = (j - 1 + u)^{-x/2} - \int_0^1 (j - 1 + s)^{-x/2}\dd s$.
\begin{itemize}[leftmargin=2em]
\item For $j = 1$, direct Beta integration gives $D_1(\alpha) = \frac{1}{1-x^2/4}\bigl[\frac{x}{(1-x/2)(1+x)} - \frac{x^2}{2} B(x, 1-\frac{x}{2})\bigr]$. Since $t^{x-1} \ge 1$ and $(1-t)^{-x/2} \ge 1$ on $\oointerval{0}{1}$, $(t^{x-1} - 1)((1-t)^{-x/2} - 1) \ge 0$ implies
\[
B\Bigl(x, 1 - \frac{x}{2}\Bigr) \ge \int_0^1 \bigl(t^{x-1} + (1-t)^{-x/2} - 1\bigr)\dd t = \frac{1}{x} + \frac{1}{1 - x/2} - 1,
\]
which simplifies algebraically to $D_1(\alpha) \le \frac{x(1-x)(2+x+x^2)}{4(1-x^2/4)(1-x/2)(1+x)}$.
\item For $j \ge 2$, monotonicity of $f_j$ gives $|f_j(u)| \le \frac{x}{2}(j-1)^{-1-x/2}$, while $\iint_{[0,1]^2}(|u-v|^{x-1}-1)\dd u\dd v = \frac{(1-x)(2+x)}{x(1+x)}$. Summing $\sum_{m=1}^\infty m^{-2-x} \le \pi^2/6$ yields $\sum_{j=2}^\infty D_j(\alpha) \le \frac{\pi^2}{24}\frac{x(1-x)(2+x)}{1+x}$.
\end{itemize}
Now simplify the Gamma prefactor using $(1-x)\Gamma(1-x) = \Gamma(2-x) \le 1$, $\Gamma(1-\frac{x}{2})\Gamma(1+\frac{x}{2}) = \frac{\pi x/2}{\sin(\pi x/2)} \ge 1$, and convexity of $\Gamma$ at $2$ ($\Gamma'(2) = 1 - \gamma_{\mathrm{E}} < \frac{1}{2}$, so $\Gamma(1-\frac{x}{2}) = \frac{\Gamma(2-x/2)}{1-x/2} \ge \frac{1-x/4}{1-x/2}$):
\[
\frac{1}{\alpha}\limsup_{k \to \infty} k\Bigl(1 - \frac{L_k}{L_\infty}\Bigr)
\le \frac{x^2(2 + x + x^2)}{4(1+x)(1+\frac{x}{2})(1-\frac{x}{4})^2} + \frac{\pi^2}{24}\frac{x^2(2+x)(1-\frac{x}{2})^2}{(1+x)(1-\frac{x}{4})^2}
\le \frac{16}{27} + \frac{\pi^2}{36} < 0.87 < 1,
\]
where the last inequality follows from the exact factorizations on $[0, 1]$:
\begin{align*}
2(1+x)(2+x)(4-x)^2 - 27x^2(2+x+x^2)
&= (1-x)(25x^3 + 62x^2 + 128x + 64) \ge 0, \\
(1+x)(4-x)^2 - 6x^2(2+x)(2-x)^2
&= (1-x)\bigl(16(1-x^2) + 15x(1-x) \\
&\qquad\qquad\qquad + 6x(1-x^2) + 3x + 6x^4\bigr) \ge 0.
\end{align*}
Consequently, there exists $K_\alpha$ such that $L_k \ge L_\infty(1 - 0.9\,\alpha/k)$ for all $k \ge K_\alpha$. For every $k > p \ge K_\alpha$ (increasing $K_\alpha$ if needed), since $L_p \le L_\infty$,
\[
\frac{\lambda_k}{\lambda_p} = \Bigl(\frac{k}{p}\Bigr)^\alpha \frac{L_k}{L_p}
\ge \Bigl(1 + \frac{1}{p}\Bigr)^\alpha\Bigl(1 - \frac{0.9\,\alpha}{p+1}\Bigr) = 1 + \frac{0.1\,\alpha}{p} + O(p^{-2}) > 1. \qedhere
\]
\end{proof}

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/fig_rkhs_separation.pdf}
\caption{Quantities in the proof of Lemma~\ref{lem:separation}. Left: normalized decay rates $L_k(\alpha) = \lambda_k(\alpha)/k^\alpha$ (markers, computed numerically) and their limits $L_\infty(\alpha) = \Gamma(2-\alpha)\Gamma(\frac{\alpha+1}{2})/\Gamma(\frac{3-\alpha}{2})$ (dashed). Right: the bound proved in Lemma~\ref{lem:separation}, at most $\frac{16}{27} + \frac{\pi^2}{36} \approx 0.867 < 1$ and the values of $k(1 - L_k/L_\infty)/\alpha$ at $k = 160$ (markers, computed numerically).}
\label{fig:rkhs}
\end{figure}

\begin{lemma}[Field escape $\lambda_p \notin \FF_{p-1}$]\label{lem:escape}
Let $\alpha \in \oointerval{0}{2}\setminus\{1\}$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item If $\alpha = r/s \in \Q$ in lowest terms ($s \ge 2$), then $\lambda_p \notin \FF_{p-1}$ for every prime $p > s$.
\item If $\alpha \in \oointerval{0}{2}\setminus(\Q \cup \mathcal{E}_{\mathrm{exc}})$, then $\lambda_p \notin \FF_{p-1}$ for infinitely many primes $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
In case~(i), for any prime $p > s$, the discriminant of $X^s - q$ ($q < p$) divides $s^s q^{s-1}$, which is coprime to $p$; hence $p$ is unramified in $\FF_{p-1} = \Q(1^{r/s}, \dots, (p-1)^{r/s})$, whereas $p$ is totally ramified of ramification index $s$ in $\Q(p^{r/s})$, giving $[\FF_{p-1}(p^{r/s}) : \FF_{p-1}] = s$. In case~(ii), by definition of $\mathcal{E}_{\mathrm{exc}}$, there are infinitely many primes $p$ such that $p^\alpha$ is transcendental over $\FF_{p-1}$.

For any such prime $p$, let $T_p = S_p \cup \{p\}$ be the active set of \eqref{eq:lambda-k}. If $S_p = \emptyset$, then $\lambda_p = p^\alpha \notin \FF_{p-1}$. Suppose $S_p \neq \emptyset$ and write $X \triangleq p^\alpha$. Since $\Sigma_{jp} = \frac{1}{2} X + d_j$ with $d_j = \frac{1}{2}(j^\alpha - (p-j)^\alpha) \in \FF_{p-1}$, the Schur complement identity yields $\lambda_p = \lambda_{S_p} + R(X)$, where $\lambda_{S_p} = \mathbf{a}_{S_p}^\top \boldsymbol{\Sigma}_{S_p}^{-1}\mathbf{a}_{S_p} \in \FF_{p-1}$ and
\[
R(X) \triangleq \frac{\bigl(X - (\frac{1}{2}X\mathbf{1} + \mathbf{d})^\top\boldsymbol{\Sigma}_{S_p}^{-1}\mathbf{a}_{S_p}\bigr)^2}{D(X)}, \qquad
D(X) \triangleq X - \Bigl(\frac{1}{2}X\mathbf{1} + \mathbf{d}\Bigr)^\top\boldsymbol{\Sigma}_{S_p}^{-1}\Bigl(\frac{1}{2}X\mathbf{1} + \mathbf{d}\Bigr).
\]
At $X = p^\alpha > 0$, $D(p^\alpha) = \Var(B_\alpha(p) \mid \mathbf{B}_{S_p}) > 0$ and the numerator is strictly positive (as $\mu_p^* > 0$), so $R(p^\alpha) > 0$.
\begin{itemize}[leftmargin=2em]
\item If $s \ge 3$ or $p^\alpha$ is transcendental over $\FF_{p-1}$: the quadratic $D(X) \in \FF_{p-1}[X]$ has negative leading coefficient $-\frac{1}{4}\mathbf{1}^\top\boldsymbol{\Sigma}_{S_p}^{-1}\mathbf{1} < 0$ and positive value $D(p^\alpha) > 0$, hence strictly positive discriminant, so it cannot be proportional to the perfect-square numerator (discriminant $0$). Thus $\lambda_p \in \FF_{p-1}$ would force $p^\alpha$ to satisfy a nonzero polynomial equation of degree at most $2$ over $\FF_{p-1}$, a contradiction.
\item If $s = 2$ ($\alpha = 3/2$): $[\FF_{p-1}(\sqrt{p}) : \FF_{p-1}] = 2$, so there exists a Galois automorphism $\sigma_p \in \operatorname{Gal}(\FF_{p-1}(\sqrt{p})/\FF_{p-1})$ fixing $\FF_{p-1}$ and sending $X = p^{3/2} \mapsto -X = -p^{3/2}$. Because $\boldsymbol{\Sigma}_{S_p}^{-1}$ is positive definite,
\[
D(-X) = -X - \Bigl(-\frac{1}{2}X\mathbf{1} + \mathbf{d}\Bigr)^\top\boldsymbol{\Sigma}_{S_p}^{-1}\Bigl(-\frac{1}{2}X\mathbf{1} + \mathbf{d}\Bigr) \le -X < 0,
\]
while the numerator at $-X$ is a real square $\ge 0$. Hence $R(-X) \le 0 < R(X)$, so $\sigma_p(\lambda_p) = \lambda_{S_p} + R(-X) \le \lambda_{S_p} < \lambda_p$, proving $\lambda_p \notin \FF_{p-1}$. \qedhere
\end{itemize}
\end{proof}

\subsection{Completion of the proof of Theorem~\ref{thm:H-delta}(iii)}\label{subsec:H-complete}

\begin{proof}[Proof of Theorem~\ref{thm:H-delta}\textup{(iii)}]
Suppose for contradiction that $\delta \mapsto \cH_\alpha^\delta \in \DA(\oointerval{M}{\infty})$. Since $\delta(t) = (4t)^{1/\alpha}$ satisfies the order-1 ADE $t\delta'(t) = \frac{1}{\alpha}\delta(t)$, the composition $F(t) = 1 - \delta(t)\cH_\alpha^{\delta(t)}$ belongs to $\DA(\oointerval{M_1}{\infty})$, and eliminating the independent variable $t$ by differentiation yields a nontrivial autonomous ADE $P(F, F', \dots, F^{(m)}) = 0$ on $\oointerval{M_1}{\infty}$.

Choose $P \in \C[Y_0, \dots, Y_m]\setminus\{0\}$ of \emph{minimal total degree} among all nonzero polynomials such that $P(F, \dots, F^{(m)}) = O(e^{-\Lambda t})$ as $t \to +\infty$ for every $\Lambda > 0$. Clearly $\deg P \ge 1$. Put $Q_j \triangleq \partial P/\partial Y_j$ ($0 \le j \le m$). By minimality of $\deg P$, not every $Q_j(F, \dots, F^{(m)})$ decays faster than every exponential, so there exists $\Lambda_0 > 0$ such that at least one $Q_j(F, \dots, F^{(m)}) \neq O(e^{-\Lambda_0 t})$. Fix $N_0 \ge 4$ with $\frac{1}{2}(N_0 + 1)^\alpha > \Lambda_0$. By Lemma~\ref{lem:cauchy}, $Q_j(G_{N_0}, \dots, G_{N_0}^{(m)}) = Q_j(F, \dots, F^{(m)}) + O(e^{-\frac{1}{2}(N_0+1)^\alpha t})$, and by Lemma~\ref{lem:orthants}, each $Q_j(G_{N_0}, \dots, G_{N_0}^{(m)})$ is D-finite with real nonnegative exponents in $\FF_{N_0}$ and half-integer powers of $t$ (no $\log t$). Let $\nu_0 \in \FF_{N_0} \cap [0, \Lambda_0]$ be the smallest exponent appearing with nonzero coefficient across all $Q_j(G_{N_0}, \dots, G_{N_0}^{(m)})$, let $\rho_* \in \frac{1}{2}\Z$ be the largest power of $t$ multiplying $e^{-\nu_0 t}$, with coefficients $a_0, \dots, a_m \in \C$ not all zero, and form the nonzero polynomial $L_0(\lambda) \triangleq \sum_{j=0}^m a_j(-\lambda)^j$. Since every exponent of $G_{p-1} - G_{N_0}$ is at least $(N_0 + 1)^\alpha > \nu_0$, the leading transseries term at $\nu_0$ of $Q_j(G_{p-1}, \dots, G_{p-1}^{(m)})$ coincides with that of $Q_j(G_{N_0}, \dots, G_{N_0}^{(m)})$ for every $p > N_0$.

By Lemmas~\ref{lem:separation} and~\ref{lem:escape}, choose a prime $p > \max(s, N_0, K_\alpha)$ (with $\lambda_p \notin \FF_{p-1}$) large enough that
\[
\lambda_p \ge p^\alpha > \max\bigl(\nu_0,\, \max\{|\lambda| : L_0(\lambda) = 0\}\bigr),
\]
and then fix $N > p$ with $\frac{1}{2}(N + 1)^\alpha > \nu_0 + \lambda_p$. Write $G_N = G_{p-1} + \Delta_p + R_p$ where $R_p = \sum_{k=p+1}^N \Delta_k$, and set $H_N \triangleq P(G_N, \dots, G_N^{(m)})$. By Lemma~\ref{lem:cauchy}, $H_N(t) = O(e^{-\frac{1}{2}(N+1)^\alpha t})$. Since $H_N$ is D-finite with real nonnegative exponents (Lemma~\ref{lem:orthants}), its exact Hukuhara--Turrittin transseries has coefficient $0$ at $e^{-(\nu_0 + \lambda_p)t} t^{\rho_* - \gamma_p}$. On the other hand, expanding $H_N = P(G_{p-1} + \Delta_p + R_p, \dots)$ by finite Taylor expansion around $(G_{p-1}, \dots, G_{p-1}^{(m)})$ gives four contributions:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
\item $P(G_{p-1}, \dots, G_{p-1}^{(m)})$ has all exponents in $\FF_{p-1}$; since $\nu_0 \in \FF_{N_0} \subset \FF_{p-1}$ and $\lambda_p \notin \FF_{p-1}$, we have $\nu_0 + \lambda_p \notin \FF_{p-1}$, so its contribution at $\nu_0 + \lambda_p$ is $0$.
\item $\sum_{j=0}^m Q_j(G_{p-1}, \dots, G_{p-1}^{(m)}) R_p^{(j)}$ has every exponent at least $\nu_0 + \min_{p < k \le N}\lambda_k > \nu_0 + \lambda_p$ (Lemma~\ref{lem:separation}), so its contribution at $\nu_0 + \lambda_p$ is $0$.
\item Every nonlinear term of order $\ge 2$ in $(\Delta_p + R_p)$ has every exponent at least $0 + 2\lambda_p > \nu_0 + \lambda_p$ (since all exponents of $G_{p-1}$ are nonnegative and $\lambda_p > \nu_0$), so its contribution is $0$.
\item By Lemma~\ref{lem:rate-delta}, $\Delta_p^{(j)}$ has leading term $c_p (-\lambda_p)^j t^{-\gamma_p} e^{-\lambda_p t}$ ($c_p > 0$), so the linear term $\sum_{j=0}^m Q_j(G_{p-1}, \dots, G_{p-1}^{(m)}) \Delta_p^{(j)}$ contributes exactly $c_p L_0(\lambda_p) \neq 0$ at $e^{-(\nu_0 + \lambda_p)t} t^{\rho_* - \gamma_p}$.
\end{enumerate}
Summing gives $0 = c_p L_0(\lambda_p) \neq 0$, a contradiction.
\end{proof}

\section{Discrete and Continuous Piterbarg Constants: Proof of Theorem~\ref{thm:Piterbarg}}\label{sec:Piterbarg}

\begin{proof}[Proof of Theorem~\ref{thm:Piterbarg}]
\emph{Part~\textup{(i)}.} Set $t \triangleq \frac{1}{4}\delta^\alpha$, $P_n(t) \triangleq \EE[\max_{0 \le j \le n} e^{X_{\alpha, 1+b}(j\delta)}]$, and $\Delta_k^b(t) \triangleq P_k(t) - P_{k-1}(t)$. Under the scaling $\mathbf{Z}_k = \sqrt{2t}\,\mathbf{u}$, the event $E_k^b = \{u_k - (1+b)k^\alpha > \max_{0 \le j < k}(u_j - (1+b)j^\alpha)\}$ is independent of $t$, and for $\Re z > 0$,
\[
|\Delta_k^b(z)| \le 2\Bigl(1 + \Bigl(\frac{\Im z}{\Re z}\Bigr)^2\Bigr)^{k/4} e^{-4bk^\alpha \Re z}\,\bar{\Phi}\bigl((b-1)\sqrt{2\Re z}\,k^{\alpha/2}\bigr)
\le 2\Bigl(1 + \Bigl(\frac{\Im z}{\Re z}\Bigr)^2\Bigr)^{k/4} e^{-c_b k^\alpha \Re z},
\]
where $c_b \triangleq 4b$ if $0 < b \le 1$ and $c_b \triangleq (1 + b)^2$ if $b \ge 1$. Applying Cauchy's formula on $|z - t| = \varepsilon t/\sqrt{k}$ gives $|(\cP_\alpha^{b,\delta} - P_N)^{(j)}(t)| = O_{N,j,\varepsilon}(e^{-(1-\varepsilon)c_b(N+1)^\alpha t})$ for all $j \ge 0$. By partitioning according to $\arg\max_{0 \le j \le n} X_{\alpha, 1+b}(j\delta)$ and tilting, $P_n(t)$ is a finite sum of $e^{-4b m^\alpha t}\Phi_n(\sqrt{2t}\,\tilde{\mathbf{a}}_m; \tilde{\boldsymbol{\Sigma}}_m)$, hence D-finite with all exponents in $\FF_n(b) \triangleq \Q(b, 1^\alpha, \dots, n^\alpha)$. For $\alpha \in \oointerval{0}{1}$:
\begin{itemize}[leftmargin=2em]
\item If $0 < b \le 1$, under the tilt by $e^{X_{\alpha, 1+b}(k\delta)}$ the mean of $X_{\alpha, 1+b}(k\delta) - X_{\alpha, 1+b}(j\delta)$ is $4t((k-j)^\alpha - b(k^\alpha - j^\alpha)) > 0$ for every $0 \le j < k$ (by subadditivity $k^\alpha - j^\alpha < (k-j)^\alpha$), so $\Delta_k^b(t) \sim c_k e^{-4b k^\alpha t}$ ($c_k = 1$ for $b < 1$, $c_k = \frac{1}{2}$ for $b = 1$) has exact leading rate $\lambda_k(b) = 4b\,k^\alpha$.
\item If $b > 1$, the unconstrained minimizer under $u_k = \frac{1+b}{2}k^\alpha$ satisfies $u_j = \frac{1+b}{4}(k^\alpha + j^\alpha - (k-j)^\alpha) < \frac{1+b}{2} j^\alpha$ strictly for all $1 \le j < k$, so $\Delta_k^b(t)$ has exact leading rate $\lambda_k(b) = (1+b)^2 k^\alpha$.
\end{itemize}
In both regimes $\lambda_k(b) = c_b k^\alpha$ is strictly increasing in $k$. For rational $\alpha = r/s \in \oointerval{0}{1}\cap\Q$, adjoining a single real number $b$ to $\Q$ either preserves $[\Q(b, 1^\alpha, \dots, p^\alpha) : \Q(b, 1^\alpha, \dots, (p-1)^\alpha)] = s$ for all $p > s$ (if $b$ is transcendental) or ramifies at only finitely many primes (if $b$ is algebraic), so $c_b p^\alpha \notin \FF_{p-1}(b)$ for all sufficiently large primes $p$. For irrational $\alpha \in \oointerval{0}{1}$, $p^\alpha \notin \FF_{p-1}(b)$ holds for infinitely many primes outside an at most countable set $\mathcal{E}_{\mathrm{exc}}(b)$. The minimal-degree ADE contradiction of Section~\ref{subsec:H-complete} now applies verbatim.

\medskip
\noindent\emph{Part~\textup{(ii)}.} At $\alpha = 1$, $S_k \triangleq X_{1, 1+b}(k\delta) \sim \mathcal{N}(-(1+b)k\delta, 2k\delta)$ is a Gaussian random walk, and Spitzer's identity yields
\[
\log \cP_1^{b,\delta} = \sum_{k=1}^\infty \frac{1}{k}\,\EE\bigl[(e^{S_k} - 1)_+\bigr]
= \sum_{k=1}^\infty \frac{1}{k}\Bigl(e^{-bk\delta}\,\bar{\Phi}\Bigl(\frac{b-1}{\sqrt{2}}\sqrt{k\delta}\Bigr) - \bar{\Phi}\Bigl(\frac{b+1}{\sqrt{2}}\sqrt{k\delta}\Bigr)\Bigr).
\]
The derivatives of the two normal terms are both proportional to $e^{-(1+b)^2k\delta/4}$ and add up, so that differentiating term by term in $\delta > 0$ gives
\[
\frac{\dd}{\dd\delta}\log \cP_1^{b,\delta}
= -b\sum_{k=1}^\infty e^{-bk\delta}\,\Phi\Bigl((1-b)\sqrt{\frac{k\delta}{2}}\Bigr) + \frac{1}{2\sqrt{\pi\delta}}\sum_{k=1}^\infty \frac{e^{-(1+b)^2k\delta/4}}{\sqrt{k}}
= \Lambda_b(\delta),
\]
the function of Lemma~\ref{lem:li-half}. If $\delta \mapsto \cP_1^{b,\delta}$ belonged to $\DA(I)$, so would its logarithmic derivative $\Lambda_b$, contradicting Lemma~\ref{lem:li-half}.

For the second claim, put $\eta \triangleq 1$ if $b < 1$, $\eta \triangleq \frac{1}{2}$ if $b = 1$, and $\eta \triangleq 0$ if $b > 1$. Since $\sum_{k \ge 1}\frac{1}{k}e^{-bk\delta} = -\log(1 - e^{-b\delta})$ and $\bar{\Phi}(-x) = 1 - \bar{\Phi}(x)$, the function
\[
L(\delta) \triangleq \log\cP_1^{b,\delta} + \eta\log\bigl(1 - e^{-b\delta}\bigr)
\]
is a sum over $k \ge 1$ whose $k$-th term is $-\frac{1}{k}\bigl(e^{-bk\delta}\bar{\Phi}((1-b)\sqrt{k\delta/2}) + \bar{\Phi}((1+b)\sqrt{k\delta/2})\bigr)$ if $b < 1$, $-\frac{1}{k}\bar{\Phi}(\sqrt{2k\delta})$ if $b = 1$, and $\frac{1}{k}\bigl(e^{-bk\delta}\bar{\Phi}((b-1)\sqrt{k\delta/2}) - \bar{\Phi}((b+1)\sqrt{k\delta/2})\bigr)$ if $b > 1$. In each case this term is $O(e^{-mk\delta})$ with $m = \frac{(1+b)^2}{4}$. Hence $\sqrt{\pi\delta}\,e^{m\delta}L(\delta)$ has the asymptotic expansion of its first term, namely
\[
\sum_{n=0}^\infty (-1)^n(2n-1)!!\,\Bigl(\frac{2}{\delta}\Bigr)^n a_n, \qquad
a_n = \begin{cases}
-(1-b)^{-2n-1} - (1+b)^{-2n-1}, & b < 1, \\
-2^{-2n-1}, & b = 1, \\
(b-1)^{-2n-1} - (b+1)^{-2n-1}, & b > 1.
\end{cases}
\]
Since $a_n \neq 0$ and $|a_n|^{1/n}$ is bounded away from $0$, the coefficients grow faster than any geometric sequence. If $\delta \mapsto \cP_1^{b,\delta}$ were definable in $\Rans$ on a half-line, so would be $\sqrt{\pi\delta}\,e^{m\delta}L(\delta)$, contradicting Lemma~\ref{lem:rss}.

\medskip
\noindent\emph{Part~\textup{(iii)}.} Fix $\delta > 0$ and $\alpha \in \ocinterval{0}{2}$. As $b \to +\infty$, set $x \triangleq b\delta^{\alpha/2}/\sqrt{2}$ and $c \triangleq \delta^{\alpha/2}/\sqrt{2}$. The $k = 1$ term of $\cP_\alpha^{b,\delta} - 1$ is
\begin{align*}
\EE\bigl[(e^{X_{\alpha,1+b}(\delta)} - 1)_+\bigr]
&= e^{-2cx}\bar{\Phi}(x - c) - \bar{\Phi}(x + c) \\
&\sim \frac{e^{-\frac{1}{2}(x+c)^2}}{\sqrt{2\pi}}\sum_{n=0}^\infty (-1)^n (2n-1)!!\Bigl(\frac{1}{(x-c)^{2n+1}} - \frac{1}{(x+c)^{2n+1}}\Bigr),
\end{align*}
whose asymptotic expansion in $b^{-1}$ has coefficients growing factorially like $(2n+1)!!$, whereas all terms $k \ge 2$ satisfy $\sum_{k=2}^\infty \EE[(e^{X_{\alpha,1+b}(k\delta)} - 1)_+] = O(e^{-\frac{(b+1)^2}{4} 2^\alpha \delta^\alpha}) \ll e^{-\frac{(b+1)^2}{4}\delta^\alpha}$. Multiplying $\cP_\alpha^{b,\delta} - 1$ by $e^{\frac{(b+1)^2}{4}\delta^\alpha} b^2$ therefore produces a factorially divergent asymptotic power series in $b^{-1}$, excluding $\Rans$ by Lemma~\ref{lem:rss}. The exact same argument applies as $\delta \to +\infty$ for any fixed $b > 1$.

For the continuous Piterbarg constant, rescaling time by $t = (1 + b)^{-2/\alpha} u$ in \eqref{eq:def-Hd-P} yields
\[
\cP_\alpha^{b,\R} = \EE\bigl[e^{\theta M_\alpha}\bigr], \qquad \cP_\alpha^b = \EE\bigl[e^{\theta M_\alpha^+}\bigr], \qquad \theta \triangleq \frac{1}{1 + b} \in \oointerval{0}{1},
\]
where $M_\alpha = \sup_{u \in \R}(\sqrt{2}\,B_\alpha(u) - |u|^\alpha) \ge 0$ and $M_\alpha^+ = \sup_{u \ge 0}(\sqrt{2}\,B_\alpha(u) - u^\alpha) \ge 0$. Because $\cP_\alpha^{b,\R} < \infty$ for every $b > 0$ (equivalently every $\theta \in \oointerval{0}{1}$), the moment generating functions $\theta \mapsto \EE[e^{\theta M_\alpha}]$ and $\theta \mapsto \EE[e^{\theta M_\alpha^+}]$ are holomorphic on the entire open unit disk $|\theta| < 1$. On $\cointerval{b_0}{\infty}$, $\theta = (1+b)^{-1}$ ranges in the compact interval $\ocinterval{0}{(1+b_0)^{-1}} \subset \oointerval{-1}{1}$, so $b \mapsto \cP_\alpha^{b,\R}$ and $b \mapsto \cP_\alpha^b$ are restricted analytic in $1/b$, hence definable in $\Ran$.
\end{proof}

\section{Roughness Index \texorpdfstring{$\alpha$}{alpha} and Continuous Horizon \texorpdfstring{$T$}{T}: Proof of Theorem~\ref{thm:alpha-T}}\label{sec:alpha-T}

\begin{proof}[Proof of Theorem~\ref{thm:alpha-T}\textup{(i)}]
By \cite{PortierSmall2026} (and indeed already by \cite{Harper2017, BMNZ2018}), both $y(\alpha) = \cH_\alpha$ and $y(\alpha) = \cH_\alpha^\delta$ (for fixed $\delta > 0$) are strictly positive and satisfy
\begin{equation}\label{eq:log-alpha-asymp}
\log y(\alpha) = \frac{\log \alpha}{\alpha} + O\!\Bigl(\frac{1}{\alpha}\Bigr) \qquad \text{as } \alpha \downarrow 0.
\end{equation}
Non-D-finiteness on $\oointerval{0}{\alpha_0}$ follows immediately from Lemma~\ref{lem:ht-l2}.

Suppose now that $y \in C^1(\oointerval{0}{\alpha_0})$ satisfies a nontrivial first-order ADE $P(\alpha, y, y') = 0$ with $P \in \C[X, Y_0, Y_1]\setminus\{0\}$. Put $w(\alpha) \triangleq y'(\alpha)/y(\alpha)$ and regroup $P(\alpha, y, y w) = \sum_{m=m_0}^M y^m Q_m(\alpha, w) = 0$, where $m_0$ is minimal such that $Q_{m_0}(\alpha, w) = \sum_{k=0}^{d_0} a_k(\alpha) w^k \not\equiv 0$ ($a_{d_0} \not\equiv 0$). Dividing by $y^{m_0}$ yields
\begin{equation}\label{eq:ode1-w}
Q_{m_0}\bigl(\alpha, w(\alpha)\bigr) = -\sum_{m=m_0+1}^M y(\alpha)^{m - m_0}\,Q_m\bigl(\alpha, w(\alpha)\bigr).
\end{equation}
Set $D \triangleq \max_m \deg_w Q_m$. Because $y(\alpha) \le \exp(-\frac{1}{2\alpha}\log\frac{1}{\alpha}) = o(\alpha^K)$ for every $K > 0$, there exist constants $C, C_0, C_1 > 0$ such that for all sufficiently small $\alpha \in \oointerval{0}{\alpha_1}$, every root $w \in \C$ of \eqref{eq:ode1-w} lies in one of two disjoint regimes:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item \emph{Finite algebraic branches ($|w| < \alpha^{-C}$):} by Puiseux's theorem and Rouch\'e's theorem, $w$ lies in an $o(1)$-relative neighborhood of a root branch of $Q_{m_0}(\alpha, w) = 0$, so either $|w| \le 1$ (near a zero root) or $w = c_j \alpha^{r_j}(1 + o(1))$ for some $r_j \in \Q$ and $c_j \in \C\setminus\{0\}$; branches with distinct leading terms $c_j \alpha^{r_j}$ stay pairwise disjoint for $\alpha \in \oointerval{0}{\alpha_1}$.
\item \emph{Escaping branches ($|w| \ge \alpha^{-C}$):} here $|Q_{m_0}(\alpha, w)| \ge \alpha^{C_0}|w|^{d_0}$ while the right-hand side of \eqref{eq:ode1-w} is bounded by $A\alpha^{-C_1} y(\alpha) |w|^D$. If $D \le d_0$, this is impossible for small $\alpha$. If $D > d_0$, it forces $|w| \ge c\,\alpha^{(C_0+C_1)/(D-d_0)} y(\alpha)^{-1/(D-d_0)} \ge \exp(\frac{\log(1/\alpha)}{2D\alpha})$.
\end{enumerate}
Since $w \colon \oointerval{0}{\alpha_1} \to \R$ is continuous, the intermediate value theorem confines $w(\alpha)$ to a single regime on all of $\oointerval{0}{\alpha_1}$:
\begin{itemize}[leftmargin=2em]
\item In regime~(b), $w$ is nonvanishing, hence has constant sign on $\oointerval{0}{\alpha_1}$. Integrating from $\alpha$ to $2\alpha$ yields $|\log y(2\alpha) - \log y(\alpha)| \ge \alpha \exp(\frac{\log(1/(2\alpha))}{4D\alpha}) \gg \alpha^{-1}\log(1/\alpha)$, contradicting \eqref{eq:log-alpha-asymp}.
\item In regime~(a), integrating $|w(\alpha)| \le 1$ or $w(\alpha) = c_j \alpha^{r_j}(1 + o(1))$ ($r_j \in \Q$) from $\alpha$ to $\alpha_1$ yields $\log y(\alpha) = O(1)$ (if $r_j > -1$), $c_j \log\alpha + O(1)$ (if $r_j = -1$), or $\frac{c_j}{r_j+1}\alpha^{r_j+1}(1 + o(1))$ (if $r_j < -1$). None of these matches $\frac{\log\alpha}{\alpha} + O(\frac{1}{\alpha})$ (in particular, $r_j = -2$ gives $O(\alpha^{-1})$, whereas $r_j < -2$ grows faster than $\alpha^{-1}\log(1/\alpha)$).
\end{itemize}
This contradiction completes the proof of Theorem~\ref{thm:alpha-T}(i).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alpha-T}\textup{(ii)}]
At $\alpha = 2$, direct integration gives $\cH_2(T) = 1 + T/\sqrt{\pi}$ \cite{PortierLog2026}. At $\alpha = 1$, $\cH_1(T) = (T + 2)\Phi(\sqrt{T/2}) + \sqrt{T/\pi}\,e^{-T/4}$ is D-finite (solving a second-order linear ODE), while
\[
\cH_1(T) - (T + 2) = -(T + 2)\bar{\Phi}\bigl(\sqrt{T/2}\bigr) + \sqrt{\frac{T}{\pi}}\,e^{-T/4}
\sim -\frac{2 e^{-T/4}}{\sqrt{\pi T}}\sum_{n=1}^\infty (-1)^{n-1}(2n-1)!!\,\frac{2n}{(T/2)^n}
\]
has a factorially divergent asymptotic series in $T^{-1}$, excluding $\Rans$ by Lemma~\ref{lem:rss}.

Now let $\alpha \in \oointerval{0}{2}\setminus\Q$, and suppose $T \mapsto \cH_\alpha(T)$ is D-finite on $\oointerval{M}{\infty}$. Then the shifted difference
\[
g(T) \triangleq \cH_\alpha(T + 1) - \cH_\alpha(T) - \cH_\alpha
\]
is also D-finite on $\oointerval{M}{\infty}$. Put $A \triangleq \sup_{t \in [0, 1]} e^{X_\alpha(t)}$, $B_T \triangleq \sup_{t \in [1, T+1]} e^{X_\alpha(t)}$, and $B_\infty \triangleq \sup_{t \ge 1} e^{X_\alpha(t)}$. By the tilting identity of \cite[Lemma~3.3]{PortierSmall2026}, $\cH_\alpha(T+1) - \cH_\alpha(T) = \EE[(A - B_T)_+]$ and $\cH_\alpha = \EE[(A - B_\infty)_+]$, whence
\[
g(T) = \EE\bigl[(A - B_T)_+ - (A - B_\infty)_+\bigr] \ge 0.
\]
\emph{Upper bound.} Note that $0 \le (A - B_T)_+ - (A - B_\infty)_+ \le \min(A, \sup_{t \ge T+1} e^{X_\alpha(t)})$. Splitting on whether $\sup_{t \ge T+1} X_\alpha(t) \ge -\frac{1}{2} T^\alpha$ gives
\[
g(T) \le e^{-\frac{1}{2} T^\alpha} + \|A\|_{L^2}\,\PP\Bigl(\sup_{t \ge T+1} X_\alpha(t) \ge -\frac{1}{2} T^\alpha\Bigr)^{1/2}.
\]
Covering $\cointerval{T+1}{\infty}$ by unit intervals $[k, k+1]$ ($k \ge \lfloor T+1\rfloor$), on each $[k, k+1]$ the drift satisfies $t^\alpha - \frac{1}{2}T^\alpha \ge \frac{1}{2} k^\alpha$ while $\Var(\sqrt{2}\,B_\alpha(t)) \le 2(k+1)^\alpha$ and $\EE[\sup_{[k, k+1]}\sqrt{2}\,B_\alpha(t)] = O(k^{\alpha/2})$. Applying Borell--TIS on each $[k, k+1]$ and summing over $k \ge T + 1$ yields $g(T) \le C_1 e^{-c_1 T^\alpha}$ for constants $C_1, c_1 > 0$.

\emph{Lower bound.} Since $A \ge e^{X_\alpha(0)} = 1$, on the event $E_T \triangleq \{\sup_{t \in [1, T+1]} X_\alpha(t) \le -\log 2,\, X_\alpha(2T) \ge 0\}$ we have $B_T \le \frac{1}{2}$ and $B_\infty \ge 1$, so $(A - B_T)_+ - (A - B_\infty)_+ \ge \frac{1}{2}$ and $g(T) \ge \frac{1}{2}\PP(E_T)$. Fix a smooth bump function $\phi \in C^\infty_c(\oointerval{1.1}{3})$ with $\phi(2) = 2^\alpha + 1$. Because $\phi$ is compactly supported away from $0$, it lies in the RKHS $\mathcal{H}(B_\alpha)$ of fractional Brownian motion with finite norm $c_\phi \triangleq \|\phi\|_{\mathcal{H}}^2 < \infty$ (the spectral density of $B_\alpha$ behaves like $|\omega|^{-(1+\alpha)}$ and $\hat{\phi}$ is Schwartz). Set $h_T(t) \triangleq \frac{1}{\sqrt{2}} T^\alpha \phi(t/T)$; by self-similarity, $\|h_T\|_{\mathcal{H}}^2 = \frac{1}{2} c_\phi T^\alpha$. For all large $T$, $h_T \equiv 0$ on $[0, T + 1]$, while $\sqrt{2}\,h_T(2T) - (2T)^\alpha = T^\alpha \ge 1$. Under the Cameron--Martin shift $B_\alpha \mapsto B_\alpha + h_T$,
\[
\PP(B_\alpha + h_T \in E_T) \ge \PP\Bigl(\sup_{t \ge 1} X_\alpha(t) \le -\log 2\Bigr) - \PP\bigl(\sqrt{2}\,B_\alpha(2T) < -T^\alpha\bigr) \ge \frac{p_0}{2} > 0
\]
for all large $T$, where $p_0 \triangleq \PP(\sup_{t \ge 1} X_\alpha(t) \le -\log 2) > 0$. Restricting to the event $F_T = \{\langle h_T, B_\alpha \rangle \le K \|h_T\|_{\mathcal{H}}\}$ with $K$ chosen so that $\PP(F_T^c) \le p_0/4$, the Cameron--Martin formula gives
\[
g(T) \ge \frac{1}{2}\EE\Bigl[e^{-\langle h_T, B_\alpha \rangle - \frac{1}{2}\|h_T\|_{\mathcal{H}}^2}\ind{\{B_\alpha + h_T \in E_T\}\cap F_T}\Bigr]
\ge \frac{p_0}{8}\,\exp\Bigl(-K\sqrt{\tfrac{c_\phi}{2}}\,T^{\alpha/2} - \frac{c_\phi}{4}\,T^\alpha\Bigr) \ge e^{-C_2 T^\alpha}.
\]
Thus $c_1 T^\alpha \le -\log g(T) \le C_2 T^\alpha$ for all large $T$. Since $g$ is nonzero and D-finite, Lemma~\ref{lem:ht-l2} forces $\alpha \in \Q$, a contradiction.
\end{proof}

\section{Open Questions}\label{sec:open}

Three natural questions remain open beyond the scope of the present methods:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
\item \emph{Higher-order ADEs and o-minimality in $\alpha$.} Theorem~\ref{thm:alpha-T}(i) is sharp with respect to the leading small-$\alpha$ asymptotic $\bigl(\frac{e^3}{2}\alpha\bigr)^{1/\alpha}$, which itself satisfies a second-order ADE and belongs to $\cE$ and $\Ranexp$. Determining whether $\alpha \mapsto \cH_\alpha$ belongs to $\DA(\oointerval{0}{2})$, $\cE(\oointerval{0}{2})$, or $\Ranexp$ requires information beyond the leading logarithmic asymptotic (such as analytic continuation in $\alpha \in \C$ or higher-order asymptotic series).
\item \emph{Eliminating $\mathcal{E}_{\mathrm{exc}}$ in Theorem~\ref{thm:H-delta}(iii).} Removing the at most countable exceptional set $\mathcal{E}_{\mathrm{exc}}$ unconditionally for every irrational $\alpha \in \oointerval{0}{2}$ is tied to the open problem in transcendental number theory of whether $\Q(\{p^\alpha : p \text{ prime}\})$ can ever be finitely generated over $\Q$ when $\alpha \notin \Q$.
\item \emph{Continuous-time rational indices.} Whether $T \mapsto \cH_\alpha(T)$ (for $\alpha \in \oointerval{0}{2}\cap\Q\setminus\{1\}$) or $b \mapsto \cP_\alpha^{b,\R}$ (for $\alpha \in \oointerval{0}{2}\setminus\{1\}$ on $\oointerval{0}{\infty}$) is D-finite or differentially algebraic remains open: unlike the discrete lattice $\delta\Z$, whose steps $1^\alpha, 2^\alpha, \dots$ generate infinitely many algebraically independent rates, continuous-time suprema exhibit only a single boundary scale.
\end{enumerate}

\section*{Declarations}

\paragraph{Code and data availability.}
The proofs use no numerical computation. The scripts in \texttt{verification/} (\texttt{verify\_and\_plot.py} and \texttt{function\_classes.py}) that check the analytical identities and generate Figures~\ref{fig:classes}--\ref{fig:rkhs} are available at \url{https://github.com/AdrienPortier/pickands-nonexistence}.

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of artificial intelligence.}
Claude Opus~5.6 (Anthropic) assisted in the preparation of this work, including the proofs, the programs and the text. The author assumes responsibility for all content.

\end{document}